\documentclass[12pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{20,71,99}
\usepackage[colorlinks=true,linkcolor=linkink,citecolor=linkink,urlcolor=linkink]{hyperref}
\makeatletter
\renewcommand{\maketitle}{\begin{center}
{\LARGE\bfseries\@title\par}\vspace{.75em}
{\large\href{https://orcid.org/0009-0002-9326-9895}{Sarvesh Kapre}}\quad
{\small Independent Researcher}\par
\smallskip{\small\@date}
\end{center}\medskip}
\makeatother
\hypersetup{pdftitle={Uniform Bounds and the First Oscillation in Greedy Bh[g] Sequences},pdfauthor={Sarvesh Kapre}}
\newcommand{\seqnum}[1]{\href{https://oeis.org/#1}{\rm \underline{#1}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\DeclareMathOperator{\lcm}{lcm}
\title{Uniform Bounds and the First Oscillation\\in Greedy \(B_h[g]\) Sequences}
\author{Sarvesh Kapre}
\date{Second edition \enspace$\cdot$\enspace 20 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Fix a position in the greedy \(B_h[g]\) sequence and increase the
number \(h\) of summands. After division by \(h^{i-1}\), the \(i\)-th
positive term has a limit for \(i\leq5\). At six it has a limit
exactly when \(g\in\{1,2,3,8,10,11,20\}\). In every other case we
compute two distinct limits. The cause is a change in the lower
digits of the fifth term that alters which sums can coincide at six.

For any fixed number of positions we also bound the period and
starting point of their eventual quasipolynomial formulas. A common
period of order \(O(g)\) and a starting point of order \(O(g^2)\)
suffice. The fourth position already requires both orders of growth.
\end{abstract}

\section{When does the sixth term settle down?}\label{question}

Start with \(w_0=0\). For positive integers \(h,g\), adjoin the least
larger integer for which each sum of \(h\) terms still has at most
\(g\) representations. Repetition is allowed and order is ignored.
A set with this property is a \emph{\(B_h[g]\) set}. We count from
\(w_1=1\), write \(w_i(h)\) for the \(i\)-th positive term at fixed
\(g\), and use zeros to fill unused places in a sum.

Allow six representations. At the fifth position, dividing by \(h^4\)
gives the same limit along all six residue classes. At the next
position two adjacent orders can give different answers even in the
limit. The entries below are limits within each column as \(h\) grows
(Theorems~\ref{five} and~\ref{corrections}).
\[
\renewcommand{\arraystretch}{1.2}
\begin{array}{c|cccccc}
 h\bmod 6&0&1&2&3&4&5\\ \hline
 6w_5/h^4 &1/4&1/4&1/4&1/4&1/4&1/4\\
 6w_6/h^5 &1/16&1/16&1/16&7/96&7/96&7/96
\end{array}
\]
What information did the first row lose? Divide \(w_5\) by \(w_4\),
then divide the remainder by \(w_3\), and continue down to \(1\).
The leading term records the scale of the first quotient. The
remainders tell us how a copy of \(w_5\) can be exchanged for smaller
summands. Those exchanges decide whether a proposed sixth term
creates seven representations of a single sum.

Increasing \(g\) need not remove the split. It persists at seven
representations, disappears at eight and returns at nine. We first
give a method for finding all the limits in a fixed position. We
then use the exchanges to determine exactly when two limits coincide.

\subsection{From an eventual formula to explicit bounds}

For \(g=1\) this construction gives the ordinary greedy \(B_h\) set.
Its rows appear in the On-Line Encyclopedia of Integer Sequences
(OEIS) as \seqnum{A365515}. Column one consists of zeros. The first
three positive terms, read as functions of \(h\), are \(1\), \(h+1\), and \(h(h+1)+1\).
These give \seqnum{A000012}, \seqnum{A020725}, and a shift
of \seqnum{A002061}. Nathanson and O'Bryant \cite{no}
found the fourth positive term, \seqnum{A369817}. The next two
columns are \seqnum{A369818} and \seqnum{A369819}.
Nathanson \cite[Problem~16]{nat} asked about quasipolynomial formulas,
and O'Bryant \cite[Sections~4 and~7]{ob} distinguished the behavior at
small orders from the eventual behavior. This distinction matters.
For instance, the eventual quartic for \(h\equiv4\pmod6\) gives
\(172\) at \(h=4\), whereas the fifth positive term is \(153\)
\cite{kapre}. For \(g>1\) we use the same least admissible integer
rule. Cilleruelo \cite{cill} studied a different greedy construction
with additional restrictions, with the order fixed and the position
growing.

A function is \emph{eventually quasipolynomial} with period \(M\)
and threshold \(H\) if for each residue \(r\) modulo \(M\) a rational
polynomial gives its values for all \(h\geq H\) in that class. We call
each such polynomial a \emph{constituent}. A period need not be the
least period. For \(g=1\), Agent 25 \cite{agent},
Stone \cite{stone}, and an earlier preprint of the author \cite{kapre}
obtained eventual quasipolynomiality with the exact degree using
parametric Presburger arithmetic \cite{bgw}. Agent 25 also gave
an effective argument for the digits using ordinary Presburger
arithmetic. We give elementary numerical bounds for the period
and the threshold that hold uniformly in the multiplicity. For a fixed number of terms, how many classes must one
inspect, and how far must one go before the formulas work on all
of them? The bounds below give sufficient values for both tasks.
The least period and earliest starting point may be smaller.

\begin{theorem}\label{main}
For every \(k\geq2\) there are explicit positive integers
\(P_k,H_k\), independent of \(g\), with the following property.
For every \(g\geq1\), the terms \(w_1,\ldots,w_k\) have a common
period and threshold
\[
 M=gP_k,\qquad H=g^2 H_k.
\]
Every constituent of \(w_i\) has degree \(i-1\) and positive leading
coefficient. With absolute implied constants, the bounds satisfy
\[
 \log(2H_k)=O(k^2\log(k+1)),\qquad
 \log\log(3P_k)=O(k^2\log(k+1)).
\]
For \(g=1\) we can replace \(P_k\) by a divisor \(P_k'\) with
\(\log\log(3P_k')=O(k\log(k+1))\).
\end{theorem}

\paragraph{Why the dependence on \(g\) stays small.}
For \(h\geq 2g\) the second weight is \(\lfloor h/g\rfloor+1\).
This is the one step at which the ratio \(h w_{i-1}/w_i\) can
grow with \(g\). At later steps these ratios are bounded in terms
of the position alone. We express equal sums as exchanges between
weights. Just one exchange count can grow with \(g\), and it
multiplies a digit whose constant term is at most one. Tracking
the resulting denominators keeps a single factor \(g\) throughout
the calculation. We take a common multiple only at the end.

\subsection{Reading the limits from two blocks}

Suppose a quotient grows affinely on each residue class. Advancing
one period cancels its constant term and reveals its slope.
Multiplying these slopes recovers the leading coefficient because
the successive weight ratios telescope. The proof in
Section~\ref{recurrence} justifies this calculation for the integer
quotients below.

Here is a finite test for convergence. For each \(0\leq r<M\), put
\(h_r=H+r\) and set
\begin{equation}\label{sample}
 J_i(r)=
 \left\lfloor\frac{w_i(h_r+M)}{w_{i-1}(h_r+M)}\right\rfloor
 -
 \left\lfloor\frac{w_i(h_r)}{w_{i-1}(h_r)}\right\rfloor,\qquad
 L_r=\prod_{i=2}^k\frac{J_i(r)}{M}.
\end{equation}
The empty product is \(1\). Thus the test uses two consecutive
blocks of prefixes of length \(k\).

\begin{corollary}\label{limits}
On the progression \(h\equiv h_r\pmod M\),
\[
 \frac{w_k(h)}{h^{k-1}}=L_r+O_{g,k}(h^{-1}).
\]
The distinct \(L_r\) are all the limit points. Each has frequency
equal to its multiplicity divided by \(M\). In particular, the
normalized term converges if and only if the \(M\) integer products
\(\prod_{i=2}^k J_i(r)\) agree.
\end{corollary}

For \(k\geq4\) neither dependence on \(g\) can be improved in order
of magnitude. Theorem~\ref{fourformula} gives the fourth term with
least eventual period \(\lcm(2,g)\). Its least starting point is
\(g(g-1)+1\) for even \(g\), \(g^2+1\) for odd \(g>1\), and \(1\)
for \(g=1\). A different argument, in Section~\ref{fifth},
gives the leading term at position five. Its error bound allows
the multiplicity to grow with the order.

There is a stronger uniformity in the leading coefficients.
At any fixed position their number stays bounded as \(g\)
increases. It is eventually periodic, and each frequency is
eventually of the form \(\rho+\sigma/g\) on residue classes
of \(g\) (Theorem~\ref{multiplicities}). The key observation
is that changing a digit can shorten one interval of
representations and lengthen another by exactly the same
amount. We give this argument in Section~\ref{rigidity}.

\subsection{Where the two limits come from}

The example at \(g=6\) extends to every multiple of six. The
larger limit of \(g w_6/h^5\) occurs on \(h\equiv-1,-2,-3\pmod g\).
There the limit is \(7/96\).
The other orders give \(1/16\). For general \(g\), even the order
of the two values can reverse. At \(g=7\) and \(14\) the exceptional
classes give the smaller value.

There are two ways through the argument.
\begin{itemize}
\item For the uniform bounds, Sections~\ref{digits}--\ref{recurrence}
turn repeated sums into inequalities for the digits. The fourth
term in Section~\ref{fourth} shows why both bounds are needed.
Section~\ref{variable} then lets the multiplicity vary.
\item For the classification, start with the exchanges in
Sections~\ref{fourth} and~\ref{fifth}. Sections~\ref{twoforms}
and~\ref{sixth} explain the two limits geometrically for large
multiplicity. Theorems~\ref{twoheights} and~\ref{corrections}
give the exact answer for fixed \(g\). Theorems~\ref{nextosc}
and~\ref{eightthm} show how the distinction survives at seven
and eight for sufficiently large \(g\).
\end{itemize}

\section{Division with remainder}\label{digits}

Two estimates explain the normalization used on the first page.
A single large candidate gives an upper bound. Counting the sums
already present gives a lower bound of the same degree in \(h\)
for fixed \(g\).

The integer \(hw_i+1\) always works at the next step. Two sums with
different numbers of copies of this integer lie in disjoint intervals.
For a fixed number of copies, the old bound on representations applies
after padding with zeros. Thus
\begin{equation}\label{growth}
 w_{i+1}\leq h w_i+1,\qquad w_i\leq 1+h+\cdots+h^{i-1}.
\end{equation}
There are \(\binom{h+i}{i}-1\) nonempty multisets of at most \(h\)
positive terms from \(w_1,\ldots,w_i\). They give positive sums at
most \(hw_i\), each at most \(g\) times. Hence
\[
 ghw_i\geq\binom{h+i}{i}-1\geq\frac{h^i}{i!}.
\]
For the last inequality, expand \((h+1)\cdots(h+i)\).

Suppose \(h\geq2g\). Then \(w_2=\lfloor h/g\rfloor+1\). Indeed,
\(g+1\) representations using \(0,1,x\) require two counts of \(x\)
differing by at least \(g\), so \(gx\leq h\). Conversely, if
\(gx\leq h\), the sum \(gx\) has such representations, using
\(0,1,\ldots,g\) copies of \(x\). Iterating \(w_{i+1}\leq hw_i+1\)
from this second term gives, for \(i\geq2\),
\[
 \frac{h^{i-1}}{g\,i!}\leq w_i\leq
 h^{i-2}\left(\frac hg+1+\frac1{h-1}\right)
 \leq\frac{2h^{i-1}}g.
\]
The factor \(g\) cancels in the ratios from the third term on.
Thus
\begin{equation}\label{ratio}
 h w_{i-1}\leq R_i w_i,\qquad R_2=g,\qquad R_i=2i!\quad(i\geq3).
\end{equation}

For the rest of Sections~\ref{digits} and~\ref{collisions} take
\(h\geq2g\) and \(d\geq2\). Fix a prefix \(w=(w_1,\ldots,w_d)\). To expand an integer \(x\geq0\),
divide by \(w_d\), divide the remainder by \(w_{d-1}\), and continue
down to \(w_1=1\). Call the quotients \(y_d,\ldots,y_1\) the
\emph{canonical digits} of \(x\). We write \(y=(y_1,\ldots,y_d)\),
so \(x=y\cdot w\). Compare vectors at the largest index where they
differ, and write \(\prec\) for this order.

For \(2\leq i\leq d\) let \(A_i\) be the expansion of \(w_i\) in
the earlier weights, padded with zeros at and above \(i\). A
nonnegative integer vector \(y\) is canonical precisely when
\begin{equation}\label{canonical}
 y_{<i}\prec A_{i,<i}\quad(2\leq i\leq d).
\end{equation}
Indeed, for one weight the claim is immediate. If all lower places are
canonical, their comparison with \(A_{i,<i}\) says that their value is
less than \(w_i\). This proves the criterion and, by the same induction,
agreement of digit order with numerical order.

Choose an integer \(S\) such that
\begin{equation}\label{choice}
 \frac{h w_d}{w_{d+1}}\leq S\leq 2(d+1)! .
\end{equation}
Such an integer exists by \eqref{ratio}. Taking the upper endpoint
always works. Smaller choices improve the product bound
in Section~\ref{recurrence}.

For \(h\geq S(S+1)\), it suffices to look for the least admissible
canonical vector satisfying
\begin{equation}\label{range}
 0\leq y_i\leq h+1,\qquad e_d\prec y,\qquad
 S y_d\geq h-S+1 ,
\end{equation}
where \(e_i\) denotes a unit vector. The true next term lies in the
box by \(w_{i+1}\leq hw_i+1\). The last inequality is equivalent to
\(y_d\geq\lfloor h/S\rfloor\), which follows for the true term from
\eqref{choice}. For any such trial, \(sx\leq h w_d\) implies
\(s\leq S\). In fact \((S+1)\lfloor h/S\rfloor>h\) in this range.

\section{Eliminating the representations}\label{collisions}

The digits of a number describe one way to make it. The greedy
test asks about \emph{all} ways. For example, replacing one
\(w_2\) by \(w_2\) copies of \(1\) leaves the sum fixed and uses
\(w_2-1\) extra places. At each higher weight we have a similar
exchange. We first bound how often an exchange can occur, then
test whether the resulting rows fit into \(h\) places.

A collision consists of \(g+1\) distinct representations of the same
sum. Cancel the common copies of the trial \(x\) and pad with zeros.
Write \(s_j\) for the remaining number of copies of \(x\) and \(a_j\)
for the counts of the old positive terms in row \(j\), with
\(0\leq j\leq g\). Number the rows so that \(s_0=0\).
Some \(s_j\) must be positive. Since \(s_jx\leq a_0\cdot w\leq hw_d\),
we have \(0\leq s_j\leq S\).

The differences \(z_j=a_0-a_j\) satisfy
\begin{equation}\label{basis}
 z_j=s_jy+u_j,\qquad
 u_j=\sum_{i=2}^d c_{ji}(e_i-A_i).
\end{equation}
We call the integers \(c_{ji}\) \emph{carries}. They are unique. To see this, eliminate the last
coordinate of an integer vector in the kernel of the weight map by
subtracting a multiple of \(e_d-A_d\). Continue downward. The first
coordinate left over is zero since \(w_1=1\).

\begin{lemma}\label{carry}
In a collision the carries in \eqref{basis} satisfy
\[
 |c_{ji}|\leq D_i,\qquad
 D_i=S+R_i+\sum_{\ell=i+1}^d D_\ell
 \quad (i=d,d-1,\ldots,2).
\]
\end{lemma}

\begin{proof}
Take the weighted sum of the coordinates strictly below \(i\).
For \(z_j\) the absolute value is at most \(hw_{i-1}\), since each
of the two old rows uses at most \(h\) places. The corresponding
part of \(y\) has value less than \(w_i\). In the sum for \(u_j\),
indices below \(i\) contribute zero, index \(i\) contributes
\(-c_{ji}w_i\), and each higher index contributes less than
\(|c_{j\ell}|w_i\) in absolute value when its carry is nonzero.
Divide by \(w_i\), apply \eqref{ratio}, and use descending induction.
\end{proof}

A \emph{pattern} consists of \(g+1\) distinct tuples
\((s_j,c_{j2},\ldots,c_{jd})\) within these bounds. The first tuple
is zero and some \(s_j\) is positive. For such a pattern define
\(z_j\) by \eqref{basis}. The next lemma removes all the unknown
representation counts at once.

\begin{lemma}\label{maximum}
Put \(b_i=\max_{0\leq j\leq g} z_{ji}\). A pattern gives a collision
if and only if
\begin{equation}\label{budget}
 \sum_{i=1}^d (b_i-z_{ji})\leq h-s_j\quad(0\leq j\leq g).
\end{equation}
\end{lemma}

\begin{proof}
The first row of old counts must dominate every \(z_j\), hence also
\(b\). Choosing \(a_0=b\) minimizes every row simultaneously. If
\eqref{budget} holds, take \(a_j=b-z_j\) and fill the unused places
with zeros. All sums equal \(b\cdot w\). Two rows with the same
\(s_j\) have distinct old counts by uniqueness in \eqref{basis}.
Conversely, any collision gives distinct tuples and satisfies
\eqref{budget}.
\end{proof}

\begin{example}\label{three}
Take \(h=4\), \(g=2\), and the prefix \(0,1,3\). The trial \(6\)
fails because
\[
 3+3+3+0=6+3+0+0=6+1+1+1.
\]
Here \(s_1=s_2=1\), \(y=(0,2)\), \(z_1=(0,2)\), and \(z_2=(-3,3)\).
The coordinatewise maximum is \(b=(0,3)\). A search requiring
distinct copy counts would miss this collision.
\end{example}

For a fixed \(j\), the left side of \eqref{budget} is the maximum
over all maps \(\sigma:\{1,\ldots,d\}\to\{0,\ldots,g\}\) of a sum
obtained by selecting one row in each coordinate. Thus
\eqref{budget} is equivalent to the inequalities
\begin{equation}\label{comparison}
 \sum_{i=1}^d(s_{\sigma(i)}-s_j)y_i
 \leq h-s_j-\sum_{i=1}^d (u_{\sigma(i),i}-u_{ji})
\end{equation}
for every \(j,\sigma\). A trial is admissible exactly when for
each pattern at least one of its inequalities fails. The normals
on the left come from a fixed finite set. Only the right sides
depend on the order \(h\) and the old digits.

\section{Finding an integer minimum}\label{minimum}

Consider a Boolean combination of comparisons \(a\cdot y\leq b\)
in \(d\) integer variables. Here \(a\in\mathbb Z^d\) and
\(|a_i|\leq S\). The right sides may be real. At a least feasible
integer point, some comparisons must be close to equality.
Otherwise one could move to an earlier integer point.

\begin{lemma}\label{slack}
Put \(K=d!S^d\), where \(S\geq1\). If \(y\) is the least feasible
integer point in the order \(\prec\), the normals of comparisons
with \(|a\cdot y-b|\leq K\) span \(\mathbb R^d\).
\end{lemma}

\begin{proof}
Suppose their rank is \(r<d\). Select \(r\) independent rows and
\(r\) columns giving a nonsingular submatrix. Add one more column.
The alternating maximal minors of this \(r\) by \(r+1\) matrix,
extended by zeros, give a nonzero integer vector \(v\) orthogonal to
all the selected rows. For \(r=0\), take a unit vector. In both cases
\[
 |v_i|\leq r!S^r,\qquad
 |a\cdot v|\leq dS r!S^r\leq K
\]
for every comparison. The comparisons close to equality do not
change at \(y+v\) or \(y-v\). All others retain their truth values
by the second bound. One of the two points precedes \(y\), a
contradiction.
\end{proof}

\begin{example}\label{rounding}
For \(2y\geq h\) in one variable the least integer is
\(\lceil h/2\rceil\). The possible equations at the minimum
are \(2y=h\) and \(2y=h+1\). The offset records the rounding.
Integrality picks one equation on each parity class.
Lemma~\ref{slack} gives a finite list of offsets for a whole system,
even when its feasible set is disconnected.
\end{example}

For \(m\geq1\) write
\[
 \mathcal L(m)=\lcm(1,\ldots,m),\qquad
 J_d^*=\left\lfloor\frac{(d+1)^{(d+1)/2}}{2^d}\right\rfloor.
\]
A square matrix of order \(d\) with entries in \(\{0,1\}\) has
absolute determinant at most \(J_d^*\). Indeed, border the matrix
\(A\) by forming
\[
 \begin{pmatrix}
  1&\mathbf 1^{\mathsf T}\\
  \mathbf 1&\mathbf 1\mathbf 1^{\mathsf T}-2A
 \end{pmatrix}.
\]
Subtracting the first row from all the others gives determinant
\((-2)^d\det A\). Hadamard's inequality gives the bound.

\begin{lemma}\label{denominator}
Use the comparisons in \eqref{canonical}, \eqref{range}, and
\eqref{comparison}, expanding lexicographic tests into individual
coordinate comparisons. Suppose the right sides are affine functions
of \(h\) with coefficients in \(q^{-1}\mathbb Z\). Choose any
\(d\) independent normals, make the comparisons equalities, and add
integer offsets to their right sides. The solution is affine in
\(h\) with a common denominator \(q\Delta\), where
\(1\leq\Delta\leq K\) and
\[
 \Delta\mid F_d,\qquad
 F_d=
 \begin{cases}
 \mathcal L(S)\mathcal L(J_d^*),& g=1,\\
 \mathcal L(S^d J_d^*),& g>1.
 \end{cases}
\]
\end{lemma}

\begin{proof}
Let \(A\) be the matrix of normals. The determinant expansion gives
\(|\det A|\leq K\). In any row, the largest and smallest entries,
including zero among the entries, differ by at most \(S\). For
\eqref{comparison} this follows by subtracting the \emph{same}
\(s_j\) in every coordinate. The other rows are multiples of unit
vectors.

After division by \(S\), each row belongs to the convex hull of the
indicator vectors and their negatives. Indeed, write the positive
part as its largest entry times a vector in the unit cube, and
do the same for the negative part. The two multipliers sum to at
most one. The unit cube is the convex hull of its vertices.
Multilinearity in the rows therefore gives
\(|\det A|\leq S^dJ_d^*\). Cramer's rule proves the assertion
with \(\Delta=|\det A|\) for \(g>1\).

For \(g=1\) each row is a nonzero signed integer multiple of an
indicator vector. Divide each equation by that multiplier. If \(l\)
is the least common multiple of the absolute multipliers and \(D\)
is the absolute determinant after division, we can take
\(\Delta=lD\). Indeed \(l\mid\mathcal L(S)\),
\(D\mid\mathcal L(J_d^*)\), and \(lD\leq|\det A|\).
\end{proof}

\section{Bounding the last possible exception}\label{recurrence}

Two operations can postpone a formula. Clearing a denominator
may split one progression into several. Comparing two candidate
digits may postpone the point at which their order is permanent.
We account for the first in \(P_k\) and for the second in \(H_k\).

We specify the bounds in Theorem~\ref{main}. For \(2\leq d<k\)
evaluate the two expressions for \(F_d\) in
Lemma~\ref{denominator} at \(S=2(d+1)!\). Denote the two values by
\(F_d^*\) for \(g>1\) and \(F_d'\) for \(g=1\). Set
\[
 P_k=\prod_{d=2}^{k-1} F_d^*,\qquad
 P_k'=\prod_{d=2}^{k-1} F_d' .
\]
The second product divides the first. Indeed the product of any
integer at most \(S\) and any integer at most \(J_d^*\) divides
\(\mathcal L(S^d J_d^*)\). Taking the least common multiple of
these products gives the assertion. For the starting point put
\begin{align}
 \overline S&=2k!,\qquad R=2^{k-1}k!,\qquad
 C=(10+2^{k+5}k)\overline S,\label{constant}\\
 Q&=(k!)^kR^k,\qquad
 B=\bigl(1+k!(C+k!)\bigr)^kR^{2k},\nonumber\\
 H_k&=\max\{\overline S(\overline S+1),\,
       1+Q^2(2k\overline S+C)B\}.\nonumber
\end{align}
The factors \(Q\) and \(B\) control the denominators and constant
terms after we remove the dependence on \(g\).

\begin{proof}[Proof of Theorem~\ref{main}]
Fix \(h\geq g^2H_k\). For \(2\leq d<k\) choose
\[
 S_d=\left\lceil\frac{h w_d(h)}{w_{d+1}(h)}\right\rceil .
\]
This choice uses the very terms we seek. We use it to prove a
uniform bound, so we do not need to predict its value at a new
order. By \eqref{growth} the ratio inside the ceiling is at least
\(1/2\). Multiplying the ratios before estimating them gives
\begin{equation}\label{cancel}
 \prod_{d=2}^{k-1} S_d
 \leq \prod_{d=2}^{k-1}\frac{2h w_d(h)}{w_{d+1}(h)}
 = (2h)^{k-2}\frac{w_2(h)}{w_k(h)}
 \leq R .
\end{equation}
In the last step use \(w_2\leq2h/g\) and \(w_k\geq h^{k-1}/(gk!)\).

\emph{Constructing affine formulas at one order.}
We construct a list of affine functions in a variable \(t\) that
give the true digits at \(t=h\). Let \(a\) be the unique integer
in \([1,g]\) with \(g\mid h+a\). The first formula on the list is
\((t+a)/g\) for \(w_2\). Start the denominator and intercept
bounds at \(q_2=B_2=g\), retaining the sharper bound
\(a/g\leq1\) for the first intercept. Suppose the digits through
\(w_d\) have coefficients in \(q_d^{-1}\mathbb Z\) and intercepts
of absolute value at most \(B_d\).

Use \(S=S_d\) in \eqref{range} and in the collision test.
Conditions \eqref{canonical}, \eqref{range}, and the exclusion
of all patterns in \eqref{comparison} give a Boolean combination
of linear comparisons. Write strict tests between integers as weak
inequalities with a unit shift. Substitute the old affine formulas
and use \(t\) for the order. The right sides are affine with
coefficients in \(q_d^{-1}\mathbb Z\), and integral at \(t=h\).

To bound the intercepts, observe that Lemma~\ref{carry} gives
\[
 \sum_{i=3}^d D_i\leq 2^{d-1}\overline S,\qquad
 D_2\leq g+2^d\overline S .
\]
Only \(D_2\) depends on \(g\). Its contribution to the intercept
of any coordinate of \(u_j\) is at most \(2D_2\), since the first
intercept is at most one. Thus each comparison has right side
with intercept of absolute value at most
\[
 S+B_d+5+2d\left(2D_2+(1+B_d)\sum_{i=3}^d D_i\right)
 \leq C B_d ,
\]
using \(B_d\geq g\). The factor \(2d\) allows a difference of two
entries at each of \(d\) coordinates.

At \(t=h\) the true digit vector is the least feasible one.
By Lemma~\ref{slack} it satisfies \(d\) independent equations
obtained by adding integer offsets of absolute value at most
\(K=d!S_d^d\) to comparison right sides. Keep these offsets fixed
and solve the equations in the variable \(t\). By
Lemma~\ref{denominator} the solution has affine coordinates with
common denominator \(q_{d+1}=q_d\Delta\), where
\(\Delta\leq K\) and \(\Delta\mid F_d^*\). Here we use
\(S_d\leq2(d+1)!\) and the divisibility of least common multiples.
For \(g=1\) we also have \(\Delta\mid F_d'\).
The cofactor expansion bounds the new intercepts by
\(d!S_d^{d-1}(C B_d+K)\). Thus we can take
\[
 B_{d+1}=\bigl(1+d!(C+d!)\bigr)S_d^{2d} B_d.
\]
By \eqref{cancel} this gives
\[
 q_k=gq,\qquad q\leq\prod_{d=2}^{k-1}d!S_d^d\leq Q,\qquad
 q\mid P_k,\qquad B_k\leq gB .
\]
For \(g=1\) we may use \(P_k'\) throughout instead of \(P_k\).
The bounds hold at every starting order \(h\geq g^2 H_k\).

\emph{Comparing two orders.}
All the proposed digits are integral when \(t\equiv h\pmod M\).
Substitute the chosen affine vector into each comparison at its
own step. The difference of the two sides has intercept of absolute
value at most \((k\overline S+C)gB\). Two corresponding digits
on lists constructed at \emph{different} orders have intercepts
differing by at most \(2gB\). Their denominators divide \(gq\)
and \(gq'\) with \(q,q'\leq Q\), respectively. Thus \(gqq'\)
clears both denominators. In either kind of comparison a nonzero
slope has absolute value at least \(1/(gQ^2)\). Hence
\eqref{constant} fixes the sign of every such difference
throughout \(t\geq g^2 H_k\). One factor \(g\) comes from the
intercepts, and one from the slopes.

The formula for \(w_2\) is the true one throughout its progression.
Now take two orders \(h,h'\geq H\) in the same class modulo \(M\).
Suppose their lists first differ at the digits of \(w_{d+1}\).
All earlier formulas are identical. At both orders the earlier
weights are therefore the true greedy prefix. At either order each
of the two proposed vectors passes its own tests, since every
comparison keeps its truth value. In particular each vector is
admissible there. For this conclusion \eqref{range} suffices to
bound the copy counts by its own \(S_d\), even at the other order.
We need \eqref{choice} only to ensure that the true minimum was
included at the order where the list was constructed.

The same vector strictly precedes the other at both orders, by
sign stability at the highest differing digit. But at one of those
orders the later vector was the greedy choice. This contradiction
proves that the lists coincide. It also explains why the use of
the actual ratios in \eqref{cancel} is legitimate.

Substituting the affine digits successively gives polynomials of
degree at most \(i-1\) for \(w_i\). The counting bound in
Section~\ref{digits} gives the exact degree and a positive leading
coefficient. The assertion for \(w_1\) is immediate.

Finally, \(\log\overline S\) and \(\log R\) are \(O(k\log(k+1))\).
Equation~\eqref{constant} gives the asserted bound for \(\log(2H_k)\).
Use \(\mathcal L(m)\leq m!\) and
\(\log J_d^*=O(d\log(d+1))\) in the two products for the periods
to get the remaining bounds.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{limits}]
On class \(r\) the top digit of \(w_i\) has slope \(J_i(r)/M\). The remainder is smaller than \(w_{i-1}\),
so
\[
 \frac{w_i(h)}{h w_{i-1}(h)}=\frac{J_i(r)}{M}+O_{g,k}(h^{-1}).
\]
Multiplication from \(i=2\) to \(k\) proves the formula. Disjoint
small intervals about the distinct limits eventually contain exactly
the classes that approach them. Each class has natural density
\(1/M\).
\end{proof}

In fact the same two blocks give every digit by affine interpolation.
One can therefore recover all the constituent polynomials. To find
the least period, check which divisors of \(M\) preserve the list
of polynomials. If another period works, its greatest common divisor
with \(M\) also works, since polynomials that agree on an infinite
intersection of progressions are identical. Checking the finitely many
orders below \(H\) against these polynomials gives the least threshold.

The limits also measure the size of successive jumps. On the class
through \(h_r\), with indices read cyclically,
\[
 \lim_{h\to\infty}\frac{w_k(h+1)-w_k(h)}{h^{k-1}}=L_{r+1}-L_r.
\]
A nonconstant cyclic list has both a rise and a fall. Thus failure of
convergence forces jumps of both signs of order \(h^{k-1}\), each
on a set of positive density. Smaller fluctuations require information
about the other coefficients.

\section{The first four positive terms}\label{fourth}

The general bounds leave room for much shorter periods. At the
fourth position a direct count gives the least one. This calculation
also shows where the parity of \(h\) first enters independently of
division by \(g\).

\begin{theorem}\label{fourformula}
Put \(T=g(g-1)\). For \(h>T\), write
\[
 m=\lfloor h/g\rfloor+1,\quad a=gm-h,\quad
 Q=\lceil h/2\rceil,\quad U=\lfloor h/2\rfloor,\quad
 L=\lceil g/2\rceil m-Q .
\]
The first three positive terms are
\begin{equation}\label{thirdformula}
 w_1=1,\qquad w_2=m,\qquad w_3=(h-g-a+2)m+a .
\end{equation}
The fourth positive term is
\begin{equation}\label{fourtheq}
 w_4=Qw_3+(U-g+1)m+A,\qquad
 A=\begin{cases}
 1,&g>1\text{ odd and }h\in\{T+1,g^2\},\\
 \max\{1,L\},&\text{otherwise}.
 \end{cases}
\end{equation}
The least eventual periods of \(w_2,w_3,w_4\) are \(g,g\), and
\(\lcm(2,g)\), respectively. The corresponding least starting
points are \(g,T+1\), and
\[
 H_g=\begin{cases}
  g^2+1,&g>1\text{ odd},\\
  T+1,&\text{otherwise}.
 \end{cases}
\]
The eventual formula at position four uses
\(A=\max\{1,L\}\) throughout, after substituting \eqref{thirdformula}.
\end{theorem}

For \(g=1\) this gives the formula of Nathanson and O'Bryant
\cite{no}. For \(g=2\) and \(h=2n+e\geq3\), where \(e\) is zero or one,
the fourth term is \((n+e)w_3+n^2\). For example, at \(h=8\)
the positive terms begin \(1,5,32,144\). For \(g=3\) we obtain
\(1,4,30,165\) at \(h=10\). The preceding order illustrates
the need for the two corrections in \eqref{fourtheq}. At \(h=9\)
the eventual polynomial gives 126, whereas the greedy choice
is 124. At the other exceptional order, \(h=7\), it gives 61
in place of 60.

The case \(h=g=1\) is immediate. In the rest of the proof, unless
we expressly test a boundary, suppose \(h>T\) and \(h\geq2\).
We use the elementary inequalities
\begin{equation}\label{basic}
 m\geq g,\qquad 1\leq a\leq\min(g,m-1),\qquad
 h\geq2g+a-2,\qquad h\geq2g+2a-4 .
\end{equation}
Indeed, \(m=g\) forces \(a\leq g-1\). For \(g\geq4\) the last
two inequalities follow from \(h\geq g(g-1)+1\). For \(g=3\)
check \(h=7,8\) directly and use \(a\leq3\) above them.
For \(g=1,2\) they follow by substitution.

\subsection{Trading one large summand for ones}\label{trades}

For \(t\geq0\) define
\[
 S_t=\{bm+c:b,c\in\mathbb Z_{\geq0},\ b+c\leq t\},
\]
and take \(S_t=\emptyset\) for \(t<0\).
Among representations of \(bm+c\) with \(0\leq c<m\), the one
with \(b\) copies of \(m\) uses the fewest places. Every other
representation replaces some copies of \(m\) by ones. It follows
that the values with at least \(j+1\) representations in \(t\)
places are precisely
\begin{equation}\label{trading}
 jm+S_{t-jm}.
\end{equation}
Indeed the canonical representation needs \(b\geq j\) and
\(b+c+j(m-1)\leq t\).

For \(0\leq c<m\) and \(b,X,Y\geq0\) we also have
\begin{equation}\label{difference}
 bm+c\in S_Y-S_X
 \quad\Longleftrightarrow\quad
 \begin{cases}
 b+c\leq Y,\quad\text{or}\\
 b+1\leq Y\ \text{and}\ m-c\leq X .
 \end{cases}
\end{equation}
After canceling common summands, the signed count of ones is
congruent to \(c\) modulo \(m\). Among the nonnegative choices,
\(c\) minimizes the positive cost. Among the negative choices,
\(c-m\) minimizes both costs. This proves \eqref{difference}.

\begin{proof}[Proof of \eqref{thirdformula}]
With positive weights \(1,x\), having \(g+1\) representations forces
the largest and smallest counts of \(x\) to differ by at least \(g\).
After cancellation, \(gx\leq h\). Conversely, if \(gx\leq h\),
the sum \(gx\) has \(g+1\) ways. Thus \(w_2=\max\{2,m\}\) for every \(h\geq1\).

Consider a trial \(x>m\). One old representation and \(g\) ways
using one \(x\) coexist exactly when
\[
 x+(g-1)m\in S_h-S_{m-a-1},
\]
by \eqref{trading}. In \eqref{difference} the second test here
applies when \(b<h\) and \(c\geq a+1\). Hence the first missing
positive integer is \((h-a+1)m+a\). Subtracting \((g-1)m\)
gives \(W=(h-g-a+2)m+a\).

By \eqref{basic}, \(h/2\leq h-g-a+2\), so \(2W>hm\).
If a sum has \(g+1\) representations after adjoining \(W\),
cancel common copies of \(W\). At least one representation now
omits \(W\), and none uses it twice. If precisely \(j+1\) of
these representations omit \(W\), then \(0\leq j<g\) and
\eqref{trading} requires
\[
 W+(g-1-2j)m\in S_{h-jm}-S_{h-1-(g-1-j)m}.
\]
The case \(j=0\) is the missing difference just found. For \(j\geq1\)
the left side exceeds \((h-jm)m\) by
\((1-a+j(m-2))m+a>0\), since \(a\leq m-1\).
Thus \(w_3=W\).
\end{proof}

\subsection{Where two intervals meet}\label{intervals}

Write
\[
 H_0=h-g-a+2,\quad W=H_0m+a,\quad
 b=U-g+1,\quad R_*=bm+A .
\]
The proposed fourth term is \(X_*=QW+R_*\). A trial below it
has the form \(x=qW+R\), where \(1\leq q\leq Q\) and
\(0\leq R<W\). We justify the upper bound on \(q\) below.
We cover small \(R\) by a sum with \(q\) or
\(q+1\) copies of \(W\). To cover large \(R\) we count backward
from the next multiple of \(W\).

\begin{lemma}\label{lowpart}
If \(W<x=qW+R\) and \(R\leq(h-q-g+1)m\), the trial fails.
\end{lemma}

\begin{proof}
Write \(R=cm+u\), \(0\leq u<m\). A sum with \(q\) copies of \(W\)
and \(g\) other representations using one \(x\) and no \(W\)
exists when
\[
 R+(g-1)m\in S_{h-q}-S_{m-a-1}.
\]
By \eqref{difference}, this works if \(c+u\leq h-q-g+1\), or
if \(c\leq h-q-g\) and \(u\geq a+1\).
The only remaining cases satisfy \(c\leq h-q-g\) and
\(2\leq u\leq a\), so \(g\geq2\).

Use the old sum \((q+1)W+(c+g-1)m\), with at most \(h\)
summands. Subtracting \(x\) leaves
\[
 W+(g-1)m-u=(h-a+1)m+(a-u).
\]
The right side uses at most \(h-1\) places. The left side keeps
one \(W\) and writes the rest as \((g-2)m+(m-u)\). Trading
zero through \(g-2\) copies of \(m\) gives another \(g-1\) ways,
each using at most \(1+(g-1)m-u\leq h-1\) places.
\end{proof}

Put \(J=\lceil g/2\rceil-1\), \(D=Q-a\), and
\(\delta=2Q-h\). The identities
\[
 2L=(2J+2-g)m+a-\delta,\qquad
 W=(b+D+1)m+a
\]
give \(D\geq0\) and \(L\geq0\). For even \(g\) we have
\(L+\delta=\lceil a/2\rceil\leq m-1\).
For odd \(g\), the numbers \(m-a\) and \(\delta\) have the same
parity. If \(m-a\geq2\), then
\(2(L+\delta)=m+a+\delta\leq2m-2\).
There is one boundary case. For odd \(g\) and \(m-a=1\),
we have \(m=g\) or \(g+1\), hence
\[
 h=(g-1)m+1\in\{T+1,g^2\},\qquad
 \delta=1,\quad L=m-1,\quad A=1 .
\]
Conversely these two orders give \(m-a=1\) for odd \(g>1\).
In all cases \(1\leq A<m\), so \(R_*<W\), as required.

For \(0\leq j<g\) set
\begin{align*}
 Z_j(R)&=W-R+(2j-g+1)m,\\
 Y_j&=(j+1)m-a-1,\qquad X_j(q)=h-q-1-jm .
\end{align*}
By \eqref{trading} the condition
\begin{equation}\label{uppertest}
 Z_j(R)\in S_{Y_j}-S_{X_j(q)}
\end{equation}
gives \(j+1\) old ways with \(q+1\) copies of \(W\) and
\(g-j\) ways using one \(x\) and no \(W\). Indeed the old sum is
\((q+1)W+jm+v\) with \(v\in S_{X_j(q)}\). Subtracting \(x\)
must give \((g-1-j)m+z\) with \(z\in S_{Y_j}\), which requires
\(z-v=Z_j(R)\).

\begin{lemma}\label{highpart}
Every trial \(W<x<X_*\) outside Lemma~\ref{lowpart}
satisfies \eqref{uppertest} with \(j=J\).
\end{lemma}

\begin{proof}
Write \(n=Q-q\). For this choice of \(j\),
\[
 Y=Y_J=D+L-1,\qquad
 X=X_J(q)=m-L-\delta-1+n .
\]
We have \(R\geq(b+n)m+1\), whence
\begin{equation}\label{strip}
 -m<Z_J(R)\leq (D-n)m+2L+\delta-1.
\end{equation}
For every \(0\leq i\leq Y\), the difference set \(S_Y-S_X\)
contains every integer in
\begin{equation}\label{blocks}
 [im-X,\ im+Y-i].
\end{equation}
Use \(i\) copies of \(m\) on the positive side and put the ones on
either side.

First suppose \(n\geq1\). Then \(X\geq0\). If \(X\geq1\),
the interval \([-m,-m+Y]\) also belongs to the difference set.
If \(X=0\), we are in the boundary case just described and
\(Z_J(R)=W-R>0\), so we may start at \(i=0\). The intervals
join without an integer gap through \(i=\min(D,Y)\). In fact,
for \(-1\leq i<D\) the required inequality is
\(X+Y-i\geq m-1\), and \(X+Y-D+1=m-\delta-1+n\).
If \(L\geq1\), the last right endpoint is \(Dm+L-1\), at least
the upper bound in \eqref{strip} since \(L+\delta\leq m\).
If \(L=0\), then \(Y=D-1\), and \((D-1)m\) suffices.

Now suppose \(n=0\). Write \(R=bm+u\). Then \(1\leq u<A\),
so \(L=A\geq2\). This excludes the boundary case and gives
\(L+\delta\leq m-1\). We have
\[
 Z_J(R)=(D+1)m+(2L+\delta-u-m).
\]
The term in parentheses lies between \(-X\) and \(L-2\), by
\(1\leq u\leq L-1\) and \(L+\delta\leq m-1\).
This is exactly the interval in \eqref{blocks} with \(i=D+1\).
\end{proof}

\subsection{Why the next integer works}\label{admission}

\begin{proof}[Proof of \eqref{fourtheq}]
Lemmas~\ref{lowpart} and~\ref{highpart} exclude every smaller
trial. We prove that \(X_*\) is admissible. We first locate
the possible numbers of copies of \(W\). We have
\begin{equation}\label{location}
 Um<W,\qquad W+R_*>(U+1)m,\qquad 2W-R_*>(h-1)m .
\end{equation}
Indeed, \(H_0\geq U\) by \eqref{basic}. If \(b\geq1\), then
\(R_*>m\). If \(b=0\), the only possibility here is \(g=2\),
\(h=3\), and \(W=5\). This proves the first two inequalities.
The last difference is
\[
 (Q-g-2a+4)m+2a-A .
\]
For \(g\geq6\), we have \(Q\geq3g-3\), so the coefficient
of \(m\) is positive. For \(g\leq5\), it suffices to check \(Q\leq3g-4\),
since \(a\leq g\). In this range the coefficient is nonnegative
and vanishes only at
\((g,h)=(2,4),(3,9),(4,16)\), where \(2a>A\).

Suppose a sum has \(g+1\) representations. Cancel common copies
of \(X_*\). Since \(2X_*>hW\), the rows now fall into two nonempty
groups, those without \(X_*\) and those with one copy.
An old row with at most \(Q-1\) copies of \(W\) has value at
most \((Q-1)W+(U+1)m<X_*\), by \eqref{location}. Every old row therefore uses at least \(Q\) copies of \(W\).
After we remove all its copies of \(W\), the remainder is at most
\(Um<W\). Thus all old rows have the same number \(Q+p\) of
copies of \(W\), for some \(p\geq0\). Write the common sum as
\((Q+p)W+v\), with \(0\leq v\leq Um\).
A new row with \(r\) copies of \(W\) must make
\[
 (p-r)W+v-R_*
\]
using \(1\) and \(m\). By \eqref{location} only \(p-r=0,1\)
are possible.

If \(v<R_*\), we have \(r=p-1\) and \(p\geq1\).
Removing \(p-1\) copies of \(W\) from every row shows that
\eqref{uppertest} must hold at \(q=Q\) and \(R=R_*\) for some
\(j\). Indeed, take \(j+1\) to be the number of old rows.
The budget \(X_j(Q)\geq0\) implies \(j\leq J\), since
\(X_J(Q)=m-L-\delta-1<m\).
At \(j=J\) the boundary case is impossible because
\(X_J(Q)=-1\) there. Otherwise,
\[
 Z_J(R_*)=Dm+2L+\delta-A.
\]
If \(L=0\), then \(a=\delta=A=1\), so this value exceeds
\(Y_Jm=(D-1)m\). Otherwise \(A=L\), and the remainder
\(L+\delta<m\) exceeds \(Y_J-D=L-1\). Its complement
\(m-L-\delta\) exceeds \(X_J(Q)\) by one. Both tests in
\eqref{difference} fail.
For \(j=J-i\) with \(i\geq1\), the target drops by \(2im\)
but the largest available value \(Y_jm\) drops by \(im^2\).
More explicitly,
\[
 Z_j(R_*)-Y_jm
 =\bigl(i(m-2)-L+1\bigr)m+2L+\delta-A>0.
\]
Indeed \(L\leq m-1\), \(m\geq2\), and \(2L+\delta-A\geq0\).
If the first coefficient vanishes, \(L=m-1\) and the remaining
term is positive.

Finally suppose \(v\geq R_*\). Write
\(v=(b+l)m+u\) with \(l\geq0\) and \(0\leq u<m\).
The old budget implies
\[
 l+u+p\leq g-1.
\]
Since \(v\geq R_*\) and \(A\geq1\), we have \(l+u\geq1\).
There is just one old way. A trade would cost \(m-1\) additional
places, too many since \(m\geq g\).

Let \(e=1\) if \(u\geq A\), and \(e=0\) otherwise. For \(r=p\)
the value left is \(lm+u-A\), which gives at most \(l+e\) ways
by counting copies of \(m\). If there is at most one further way
with \(r=p-1\), the total is at most
\[
 1+l+e+\mathbf 1_{\{p\geq1\}}\leq g,
\]
since \(e\leq u\). Otherwise \(p\geq1\). For \(r=p-1\) the
remaining value \(W+lm+u-A\) has canonical cost at least
\(H_0+l+e\). Indeed, if \(a+u-A<0\), borrowing one \(m\)
leaves at least one unit. If \(u\geq A\), the positive increment
\(a+u-A\) costs at least one place.

Two ways therefore require
\[
 H_0+l+e+m-1\leq h-p,\qquad
 l+e\leq g+a-1-p-m\leq g-3.
\]
Three ways would require \(l+e\leq g+a-p-2m<0\), which is
impossible. The total is at most \(1+(g-3)+2=g\).
This contradiction proves admissibility.
\end{proof}

\subsection{The last exception and the period}\label{sharp}

\begin{proof}[Proof of sharpness in Theorem~\ref{fourformula}]
For \(g=1\) all three formulas start at order 1.
For \(g>1\) the second term differs from \(m\) for the last time
at \(h=g-1\). At \(h=T=g(g-1)\) we have \(m=a=g\), and the
polynomial in \eqref{thirdformula} gives \(W=(h-2g+3)m\).
In fact \(w_3=W+1\). To see this, choose \(j=1\) in the test for the
third term. Every \(m<x\leq W\) satisfies
\[
 x+(g-3)m\in S_{h-m}-S_{m-1},
\]
since the difference contains all integers from \(0\) through
\((h-m)m\) by \eqref{difference}. At \(W+1\) the test for \(j=0\)
has an empty second set, and each test for \(j\geq1\) exceeds the
largest possible difference. Indeed the excess is
\((j-1)(m-2)m+1\). Also \(2(W+1)>hm\), as required to rule out
two copies.

For odd \(g>1\), the two corrections in \eqref{fourtheq} reduce
the eventual values by \(m-2>0\). The last one is at \(h=g^2\).
For even \(g\), return to \(h=T\). When \(g=2\) the eventual
fourth term gives \(3\), which cannot be the fourth positive
term. Suppose \(g\geq4\).
Set \(c=(g-2)^2/2\). The proposed fourth term is
\(X_*=Qw_3+cm\). Consider
\[
 (Q+1)w_3+(c+g-2)m=X_*+w_3+(g-2)m .
\]
The left side uses \(Q+c+g-1\leq h\) places. On the right,
trade any number of the \(g-2\) copies of \(m\) for ones.
This gives \(g-1\) ways with at most \(2+(g-2)m\leq h\)
places. A further way replaces \(w_3+(g-2)m\) by
\((h-g+1)m+1\). It uses \(h-g+3\leq h\) places including
\(X_*\). Thus \(X_*\) is forbidden.

For any eventual period, the constituent through the exceptional
order must agree with our polynomial there, since the two agree
along an infinite progression. This proves sharpness for every
period.
\end{proof}

\begin{proof}[Proof of the period assertion in Theorem~\ref{fourformula}]
The formula \(w_2=(h+a)/g\) has least period \(g\), since \(a\)
runs through \(1,\ldots,g\). For the third term,
\[
 gW=h^2+(2-g)h+a(2-a).
\]
The function \(a\mapsto a(2-a)\) is strictly decreasing on the
positive integers. Thus the least period is again \(g\).

At position four we have period \(\lcm(2,g)\). In fact \(a\) depends
only on \(h\bmod g\), and \(L\) is constant on each class if \(g\)
is even and positive in the stated range if \(g\) is odd. Write
\(\eta=1\) for odd \(g\) and \(\eta=0\) for even \(g\).
The quadratic and linear coefficients of \(2g w_4\), respectively,
are
\[
 3-g+\delta,\qquad
 a(3-a)+2-2g+(1-g)\delta+\eta .
\]
The first forces every period to be even. For \(g\geq3\) the
value \(g(3-g)\) occurs only at \(a=g\) among \(1\leq a\leq g\).
The second coefficient thus distinguishes the multiples of \(g\)
within each parity class in which they occur. Translating a large
multiple of \(g\) by any period shows that \(g\) divides that
period. For \(g=1,2\) parity alone suffices.
\end{proof}

\section{A change at the fifth term}\label{fifth}

The fourth term has the same leading coefficient after we multiply
by \(g\), whatever the multiplicity. At the next step there is a
sharp distinction between \(g=1\) and \(g=2\). The coefficient then
stays the same for all larger \(g\).

\begin{theorem}\label{five}
Uniformly for \(h\geq1\) and \(g\geq2\), we have
\[
 w_3=\frac{h^2}{g}+O(h),\qquad
 w_4=\frac{h^3}{2g}+O(h^2),\qquad
 w_5=\frac{h^4}{4g}+O(h^3).
\]
In particular, \(g w_5/h^4\) tends to \(1/4\) whenever
\(g\geq2\) and \(g=o(h)\). At \(g=1\) the corresponding limit
is \(1/3\) \cite{kapre}.
\end{theorem}

One trade from \eqref{trading} will do much of the work.
Replace a copy of \(w_2\) by ones. After a change of scale,
this gives a string of points spaced \(1/g\) apart in one
coordinate. We average along this coordinate for the lower bound.
In the other direction we place the strings so that even the most
unfavorable translate contains at most \(g\) points.

\subsection{Strings of representations}\label{strings}

Put \(\delta=g/h\). It suffices to work with \(\delta\) smaller
than a fixed positive constant. Otherwise \(w_2=O(1)\) and
\eqref{growth} gives all three estimates. All constants below are
absolute. For \(2\leq d\leq4\) take the positive weights
\(w_1,\ldots,w_d\). Divide their count vectors by \(h\). The region
for a sum is then the simplex
\[
 \mathcal S(L)=\{x\in\mathbb R^d:x_i\geq0,\ \sum x_i\leq L\}
 \qquad\text{with }L=1.
\]
When one place is reserved for a new term, take \(L=1-1/h\).

The integer vectors \(K_i=A_i-e_i\), \(2\leq i\leq d\), form a
basis of the relations among the weights, by \eqref{basis}.
We use the following approximations, padding with zeros on the right.
Put \(\theta=0\) for even \(g\) and \(\theta=1/(2g)\) for odd \(g\).
\begin{equation}\label{models}
 B_2=(1/g,0),\qquad B_3=(0,1,0),\qquad
 B_4=(\theta,1/2,1/2,0).
\end{equation}
We shall verify in succession that
\begin{equation}\label{modelerrors}
 K_2/h=B_2+O(1/h),\qquad K_i/h=B_i+O(\delta)\quad(3\leq i\leq d).
\end{equation}
The first estimate follows from \(w_2=m\). At each step we use
only estimates already established.

Write \(\Lambda_d=\sum_{i=2}^d\mathbb Z B_i\). Given a trial
\(X=\sum_{i=1}^d Y_iw_i\), choose \(y\) with bounded coordinates
and \(Y/h=y+O(1/h)\). We use two families of points,
\begin{equation}\label{families}
 \Lambda_d,\qquad y+\Lambda_d.
\end{equation}
The first describes representations using one \(X\), the second
representations omitting it. Indeed, adding \(Y\) to an old count
vector replaces one \(X\) by old terms. A common translation is
allowed.

We record both directions of the comparison. Throughout the
argument, bounded points and translations can be taken in a fixed
box, for example with coordinates of absolute value at most 10.

\begin{enumerate}
\item If a common translate of the families has \(g+1\) points in
\(\mathcal S(1-C\delta)\), meeting both families, then the trial
fails, for a sufficiently large absolute \(C\).
\item Conversely, if \(2X>hw_d\) and the trial fails, a common
translate has \(g+1\) points in \(\mathcal S(1+C\delta)\), meeting
both families. In this direction we may take the last coordinate
of the translation to be zero.
\end{enumerate}

To prove these assertions, observe that the first \(d-1\) coordinates
of \(gB_2,B_3,\ldots,B_d\) form a triangular matrix with diagonal
entries at least \(1/2\) and bounded entries. Its inverse is bounded.
By \eqref{modelerrors} the same holds for the actual scaled basis
with its first vector multiplied by \(g\). Consequently bounded
differences require \(O(g)\) copies of the first vector and \(O(1)\)
copies of each other vector. Changing bases moves every point by
\(O(\delta)\).

For the first assertion, keep these integer coefficients and use
the actual relations. Thus before translation the points have the
form
\[
 \frac1h\biggl(sY+\sum_{i=2}^d c_iK_i\biggr),\qquad
 s\in\{0,1\}.
\]
They represent the same sum after including \(1-s\) copies of \(X\).
Round the common translation to the grid of
mesh \(1/h\), increasing each coordinate by \(O(\delta)\) as
needed to keep every count nonnegative. The loss in the sum of
coordinates is \(O(\delta)\), including the place for \(X\).
This produces \(g+1\) different representations of one integer.
For the converse, cancel common copies of \(X\). The old set is
valid, and \(2X>hw_d\), so both counts zero and one occur, and
there are no others. Use a row containing \(X\) as origin. The
differences have the asserted form in the actual basis. Change
back to \eqref{models} and translate upwards by \(O(\delta)\)
in the first \(d-1\) coordinates. In the last coordinate the
model has only the two values \(0,y_d\), where we take \(y_d\)
positive in all applications of the converse. Removing the
nonnegative last coordinate of the original translation costs
nothing. This proves the assertions.

\subsection{Averaging gives three lower bounds}\label{averaging}

Let \(\pi\) delete the first coordinate and use the norm
\(\|z\|_1=\sum_i|z_i|\). For the greedy trial, take its canonical
digits and \(y=Y/h\). For any such bounded representative
\(v\in y+\Lambda_d\) we have
\begin{equation}\label{twostrings}
 \|\pi v\|_1\geq 1-2C\delta .
\end{equation}
Indeed, consider the two strings through \(0\) and \(v\) parallel
to \(B_2\). Translate their projections until the minimum in
each coordinate is zero. The two projected coordinate sums \(a,b\)
now add to \(\|\pi v\|_1\). Put \(L=1-C\delta\).
Averaging the remaining translation over an interval of length
\(1/g\), the mean number of points in the simplex is
\[
       g\max(0,L-a)+g\max(0,L-b).
\]
This follows by integrating the indicator of an interval over
one spacing. If \(a+b<1-2C\delta\), the mean exceeds \(g\).
No one string can supply more than \(g\) points since \(L<1\).
The first comparison gives a contradiction.

Write \(T=y_d\). At \(d=2\), \eqref{twostrings} gives
\(T\geq1-O(\delta)\), and \eqref{growth} gives the reverse bound
up to \(O(1/h)\). The first digit of \(w_3\), divided by \(h\),
is \(O(\delta)\). For \(h\leq g^2\) this follows from the digit
bound \(m/h\leq 1/g+1/h\). For \(h>g^2\) the first digit is
\(a\leq g\) by \eqref{thirdformula}. This proves
\eqref{modelerrors} through \(i=3\).

At \(d=3\) reduce the second coordinate modulo 1 to distance at
most \(1/2\) from zero. Thus \(T\geq1/2-O(\delta)\).
At \(d=4\), once \eqref{modelerrors} holds through \(i=4\),
the same lower bound follows from a square grid. Indeed the
lattice in coordinates two and three is generated by \((1,0)\)
and \((1/2,1/2)\). The map
\[
        (x,z)\longmapsto(x+z,x-z)
\]
takes it onto \(\mathbb Z^2\) and takes the sum norm to the
maximum norm. Rounding both coordinates gives a representative
with sum norm at most \(1/2\) in these two slots.

\subsection{Placing the strings}\label{placing}

Choose \(\epsilon=(C+1)\delta\), taking \(\delta\) small enough
that \(\epsilon<1/16\). Round the trial digits \(hy\) upwards.
In the following two trials \(y_d=1/2+4\epsilon\), so \(2X>hw_d\).
We shall show that in the enlarged simplex of the second comparison
there is no translate with more than \(g\) points meeting both
families. We call the first-coordinate interval left after fixing
the other coordinates the room for a string. In an interval of
length strictly less than \(a\), a string has at most
\(\lceil ga\rceil\) points. Two strings whose first coordinates
differ by \(1/(2g)\) modulo \(1/g\) interlace. If each has room
less than \(a\), their combined count is at most \(\lceil2ga\rceil\).
For instance, at \(g=3\) each of two strings with room just below
\(1/2\) might contain two points. If one is displaced by \(1/6\),
the two strings together have spacing \(1/6\). Four points would
need room at least \(1/2\).

At \(d=3\) take
\[
       y=(\theta,1/2-\epsilon,1/2+4\epsilon).
\]
Write \(u\in[0,1)\) for the residue of the translated first
family in coordinate two. The second family needs a coordinate
less than \(1/2-3\epsilon\). This is possible only if
\(u\geq1/2+\epsilon\), by subtracting one. Each family now has
just one possible string, with room less than \(1/2\).
For even \(g\) each contains at most \(g/2\) points. For odd \(g\)
they interlace. Thus \(T=1/2+O(\delta)\) for the greedy choice.
In comparing with this trial, all digits below the top contribute
\(O(1/h)\) to \(X/(hw_d)\), by the lower bounds on the preceding
ratios.

By \eqref{twostrings} the greedy second digit divided by \(h\)
must now be \(1/2+O(\delta)\), since it is between 0 and
\(1+O(1/h)\) and its distance to the nearest integer is at least
\(1/2-O(\delta)\). The first digit divided by \(h\) is
\(\theta+O(\delta)\). As before, for \(h\leq g^2\) use the bound
\(m/h\). For \(h>g^2\) use \eqref{fourtheq}, in which
\(A=\theta h+O(g)\) and the displayed digits are canonical.
This proves the remaining estimate in \eqref{modelerrors}.

At \(d=4\) take
\[
 y=(z,p,p,1/2+4\epsilon),\qquad p=1/4-\epsilon,\qquad
 z=\begin{cases}1/(2g),&g\text{ even},\\0,&g\text{ odd}.\end{cases}
\]
In coordinates two and three, the first family lies on a half-grid.
Write \(u,v\in[0,1/2)\) for the two residues. The points are
\((u+i/2,v+j/2)\) with \(i+j\) of one fixed parity. The second
family adds \((p,p)\). Its projected coordinates must have sum
less than \(1/2-3\epsilon\), so each is below \(1/2\). There is
only one possible pair. To reduce to it we subtract \(1/2\)
from \(u+p\) or \(v+p\) whenever required. Each subtraction
requires the corresponding residue to be at least
\(1/4+\epsilon\).

If the parity is even, zero subtractions give a sum at least
\(2p>1/2-3\epsilon\). Thus both subtractions are required.
Now \(u+v\geq1/2+2\epsilon\). The first family has only the pair
\((u,v)\) available, and each family has room less than \(1/2\).
For odd \(g\) the two strings interlace, since subtracting
\((1/2,1/2)\) changes the first coordinate by \(-\theta\).
For even \(g\) the separate counts suffice.

If the parity is odd, there is one subtraction, so
\(u+v\geq1/4+\epsilon\). The two possible pairs of the first
family are \((u+1/2,v)\) and \((u,v+1/2)\). The second family's
pair has sum \(u+v-2\epsilon\). Thus all three strings have
room less than \(1/4\). For even \(g\geq4\) their total is at
most \(3\lceil g/4\rceil\leq g\). For odd \(g\geq3\) the first
two interlace, giving a total of at most
\(\lceil g/2\rceil+\lceil g/4\rceil\leq g\).
Finally, for \(g=2\) the first two have the same first-coordinate
residue, and the third differs by \(1/4\). It cannot contribute
when either of the first two does. This proves the upper bound.

We have obtained successive ratios \(w_{d+1}/(h w_d)\) equal to
\(1,1/2,1/2\), respectively, up to \(O(\delta)\). Multiplication
starting with \(w_2=h/g+O(1)\) proves Theorem~\ref{five}.

\section{Which multiplicities give a limit?}\label{variable}

So far we have fixed \(g\) and varied \(h\). Now fix a
position \(k\geq2\) and let \(g\) vary. Write \(N_k(g)\)
for the number of limit points of \(w_k(h)/h^{k-1}\)
as \(h\) tends to infinity. The period \(gP_k\) leaves
room for \(gP_k\) different limits. At position four the
period is already unbounded, yet \(N_4(g)=1\) for every
\(g\). How many different leading coefficients can occur in
a fixed column?

\begin{theorem}\label{multiplicities}
For every fixed \(k\), the function \(N_k(g)\) is bounded
and eventually periodic in \(g\). More precisely, there is a
computable modulus such that on each residue class, for all
sufficiently large \(g\), one can list the distinct limits and
their frequencies in the form
\begin{equation}\label{limitsplit}
 \frac{1}{g}\prod_{i=3}^k\left(\alpha_i+\frac{\beta_i}{g}\right),
 \qquad
 \rho+\frac{\sigma}{g},
\end{equation}
with a fixed finite list of rational constants.
\end{theorem}

There are two parts to the proof. First we describe how the
digits depend on the parameters. This leaves open the possibility
that a digit slope takes a new value at every remainder modulo
\(g\). We then use the greedy rule. We change a digit and
recover a forbidden sum by redistributing its representations
among the intervals. This forces the limiting digits to lie in a finite set.

The difficulty in varying \(g\) is that a collision has \(g+1\)
rows. We can sometimes see several rows at once. For example, take
\(g=3\) and \(h=9\). The last rejected trial before the fourth
term is \(123\). To see why it fails, write
\[
 131=5\cdot23+4\cdot4=123+u\cdot4+(8-4u)\cdot1
 \qquad(0\leq u\leq2).
\]
The two endpoints \(u=0,2\) suffice to check that all three new
rows have room for their summands. In the notation of \eqref{basis}
the old row gives \(a_0=(0,4,5)\), the trial has \(y=(0,2,5)\),
and the new rows have \(s=1\), \(c_3=0\), and \(c_2=2-u\).
We use the same observation to describe arbitrarily many rows
with a fixed number of integers.

A set of integer tuples is \emph{Presburger definable} if a formula
using addition, order, integer constants, logical connectives, and
integer quantifiers describes it. Multiplication by a fixed integer
and congruences to fixed moduli are allowed. A function is definable
if its graph is. We use the fact that such a function is rational
affine on each of finitely many pieces given by linear inequalities
and congruences to fixed moduli \cite[Theorem~1]{cluckers}.

For clarity, one can obtain this fact by eliminating one variable
at a time. For an existential quantifier write the conditions as a
finite disjunction of systems of inequalities and congruences.
Split into residue classes to settle the congruences and substitute
the prescribed residue plus a multiple of the modulus for the
variable to be removed. The new variable has a finite list of lower
and upper bounds, either list possibly empty. Round these bounds
inward, splitting the other variables into further residue classes
to make each rounded bound affine. An integer exists exactly when
each lower bound is at most each upper bound and the conditions
independent of that variable hold. Negation treats universal
quantifiers. To recover a single output coordinate, leave it to
the end. On every nonempty piece its largest lower bound and
smallest upper bound must agree by uniqueness. Comparing the
bounds gives the claimed finite description.

\subsection{One interval for each type}\label{types}

Take integers \(m,g,a\) with \(1\leq a\leq g<m\) and set
\(h=gm-a\). We assume \(h\geq\overline S(\overline S+1)\),
with \(\overline S=2k!\). This excludes only finitely many triples.
Then \(h\geq2g\) and \(w_2=m\). Split every digit \(y_i\) as
\begin{equation}\label{split}
 y_i=mY_i+Z_i,\qquad 0\leq Y_i\leq g,\quad 0\leq Z_i<m .
\end{equation}
The range suffices since \(y_i\leq h+1\leq gm\).

\begin{lemma}\label{splitgraph}
The split digits of \(w_2,\ldots,w_k\) are Presburger definable
functions of \((m,g,a)\).
\end{lemma}

\begin{proof}
The digit for \(w_2\) splits as \((1,0)\). Suppose we have the split
digits up to \(w_d\), where \(2\leq d<k\). Take \(S=2(d+1)!\)
and consider a trial satisfying \eqref{canonical} and \eqref{range}.
In a pattern, group rows by their \emph{type}
\[
 \tau=(s,c_3,\ldots,c_d).
\]
Lemma~\ref{carry} leaves a fixed finite list of types, independent
of \(g\). Only \(c_2\) can range over an interval of increasing length.

For each type present, keep the smallest and largest values
\(\ell_\tau,u_\tau\) of \(c_2\) and insert all integers between
them. This does not change the maximum in any coordinate of the
vectors \(z_j\), since \(z_j\) is affine in \(c_2\) within a type.
For the same reason the budget \eqref{budget} is tightest at an
endpoint. Thus a collision exists exactly when we can choose a
subset of types and intervals satisfying the following conditions.
\begin{enumerate}
\item The zero type has an interval containing zero, and some
chosen type has \(s>0\).
\item The endpoints satisfy
\(-D_2\leq\ell_\tau\leq u_\tau\leq D_2\) and
\(\sum_\tau(u_\tau-\ell_\tau+1)\geq g+1\).
\item The endpoint rows satisfy \eqref{comparison}, with both
\(j\) and the values of \(\sigma\) ranging over the endpoint rows.
\end{enumerate}
Indeed, the endpoint test gives \eqref{budget} for every inserted
row. The construction in Lemma~\ref{maximum} then gives at least
\(g+1\) distinct representations.

We have bounded the number of variables. We must also eliminate
products of variables. After \eqref{split} and \(h=gm-a\), each
individual comparison has the form
\[
 mU+V\leq0 ,
\]
where \(U,V\) are integer affine functions of the parameters, the
split digits, and the endpoints. In \eqref{basis} the only variable
carry multiplies \(e_2-A_2=e_2-me_1\). All other carries are fixed
by the types. This explains why no other products occur.
Since \(g<m\), every endpoint has absolute value at most \(m\)
plus a constant depending only on \(k\). Thus \(|V|\leq C_k m\)
for a fixed positive integer \(C_k\). The comparison is equivalent
to the finite disjunction
\[
 \bigvee_{b=-C_k}^{C_k}\bigl(U\leq b\ \text{ and }\ V\leq-bm\bigr).
\]
For the forward implication take \(b=\max\{U,-C_k\}\).

We can therefore exclude all collisions by a Presburger formula.
The order of two digits is the lexicographic order of their
pairs in \eqref{split}. Requiring that no earlier canonical trial
in the range passes the same test defines the greedy choice.
This completes the induction.
\end{proof}

There is a short second proof of the dependence on \(g\) in
Theorem~\ref{main}. Apply the finite affine description to all
the split digits. In an inequality involving \(m\), the terms
independent of \(m\) have absolute value at most a constant times
\(g\), since \(1\leq a\leq g\). Thus for \(m\) above a fixed
multiple of \(g\), only congruences can change the piece when
\(m\) increases. On each resulting progression \(Y_i\) is bounded
by \(g\), hence constant in \(m\), so \(mY_i+Z_i\) is affine in
\(m\). A step of fixed size in \(m\) corresponds to a step of
that size times \(g\) in \(h\). This recovers both orders of
growth. The determinant argument in Section~\ref{recurrence}
also controls the constants as \(k\) increases.

\subsection{Moving a digit and keeping the representations}\label{rigidity}

We prove the finiteness assertion needed to control the slopes.
In this argument both \(g\) and \(m=\lfloor h/g\rfloor+1\)
tend to infinity. Neither need grow faster than the other.

A small example shows the cancellation. Take \(h=11\) and \(g=3\).
The first three weights are \(1,4,37\). Both \(45\) and \(57\)
are rejected as the next weight. Group the four representations
of each sum by the number \(s\) of copies of the proposed weight.
The entries in the table count only the weights \(1,4,37\), in
that order.
\[
\begin{array}{c|c|c}
 s & \text{sum }119\text{ with }45 & \text{sum }131\text{ with }57\\ \hline
 0 & (0,2,3),\ (4,1,3) & (0,5,3)\\
 1 & (0,0,2)           & (0,0,2)\\
 2 & (1,7,0)           & (1,4,0),\ (5,3,0)
\end{array}
\]
One representation moves from the first group to the last.
Count all the positive summands, including the \(s\) copies.
The largest counts in the three groups are \(8,3,10\) in both
columns. Here \(m=4\), and the change \(57-45\) adds
\(m-1\) copies of the weight \(m\) to the trial. In the proof
below the corresponding direction is \((q_2,q_3)=(1,0)\).

\begin{lemma}\label{rigid}
For fixed \(d\geq2\), let \(y\) be the canonical digits of
\(w_{d+1}\). The possible subsequential limits of
\((y_2,\ldots,y_d)/h\) as \(g,m\to\infty\) belong to a
computable finite set of rational vectors.
\end{lemma}

\begin{proof}
The first digit is less than \(m\), so \(y_1/h\to0\).
Pass to a subsequence on which all the divided digits through
position \(d+1\) converge. This is possible by \eqref{growth}.
Write \(v_i=\lim y_i/h\) and \(p_{ji}=\lim A_{j,i}/h\)
for \(2\leq i<j\leq d\). By induction the earlier rows \(p_j\)
come from fixed finite rational lists. For \(d=2\) there are no
such rows.

\paragraph{A trial just below the greedy choice.}
Take an integer vector \(q=(q_2,\ldots,q_d)\) whose last
nonzero entry is positive. Write \(Q=\sum_{i=2}^d q_i\).
We will choose \(q\) later. Put
\begin{equation}\label{displacement}
 D=m\sum_{i=2}^d q_i e_i-Qe_2,\qquad y'=y-D .
\end{equation}
The highest weight affected dominates all lower ones by
\eqref{ratio}. Hence \(0<D\cdot w=O_q(mw_d)\).
Since \(m/h\to0\), the integer \(y'\cdot w\) lies strictly
between \(w_d\) and \(w_{d+1}\) for all large parameters.
Its coefficients need not be canonical. By greediness it
has a collision.

We can use the same finite list of types for every fixed
choice of \(q\), once the parameters are large enough.
Indeed, we may take \(s\leq S'=4(d+1)!\) by \eqref{ratio}.
For \(2\leq i\leq d\) the part of \(y'\cdot w\) below \(w_i\)
has absolute value at most \(2w_i\). This holds for \(i=2\)
since \(D_1=0\), and otherwise the change is
\(O_q(mw_{i-1})=o(w_i)\). Thus in Lemma~\ref{carry}
one may replace \(S\) in the carry bounds by \(2S'\).
In particular \(c_2=O_d(g)\) and the other carries are bounded
in terms of \(d\) alone.

\paragraph{The room available to a type.}
For any nonempty collection \(E\) of these types and any vector
\(x=(x_2,\ldots,x_d)\), define
\begin{align*}
 Z_{\tau i}(x)&=s_\tau x_i-\sum_{j>i}c_{\tau j}p_{ji},
 & B_i(x)&=\max_{\tau\in E} Z_{\tau i}(x),\\
 r_\tau(x)&=1-\sum_{i=2}^d\big(B_i(x)-Z_{\tau i}(x)\big).
\end{align*}
Here \(s_\tau\) is the number of copies of the trial in a row
of type \(\tau\). The function \(r_\tau\) measures the fraction
of the \(h\) places left after paying for coordinates \(2\)
through \(d\).

For the true digits we have
\begin{equation}\label{roomcapacity}
 \sum_{\tau\in E}\max(0,r_\tau(v))\leq1 .
\end{equation}
Otherwise keep only types with positive room. Choose
\(\epsilon>0\) so small that the numbers
\(r_\tau(v)-\epsilon\) are positive and still sum to more than
one. In \eqref{basis} use all the carries
\(0\leq c_2\leq\lfloor g(r_\tau(v)-\epsilon)\rfloor\)
for these types, with the true digits \(y\).
Take the coordinatewise maximum \(b\) of the resulting vectors
\(z\). In coordinates \(i\geq2\), \(z_i/h=Z_{\tau i}(v)+o(1)\)
uniformly, since \(g/h\to0\). Thus \(b_i/h\leq B_i(v)+o(1)\).
In the first coordinate \(b_1=O_d(m)\) and
\(b_1-z_1\leq mc_2+O_d(m)\). Since \(mg/h\to1\), each row
\(b-z\), together with its \(s_\tau\) copies of the new weight,
uses at most \(h\) places. All these rows have sum \(b\cdot w\)
and are distinct by \eqref{basis}. There are more than \(g\)
of them, a contradiction.

For the collision at \(y'\), fill the intervals as in
Section~\ref{types} and pass to a subsequence with a fixed set
\(E\) of occupied types. Write \([\ell_\tau,u_\tau]\) for
the interval of carries \(c_2\). Pass again to a subsequence
so that \((u_\tau-\ell_\tau)/g\to\lambda_\tau\) for each type.
At its upper endpoint the first count is at least
\(m(u_\tau-\ell_\tau)\), by comparison with the lower endpoint.
The other divided counts tend to \(B_i(v)-Z_{\tau i}(v)\).
Consequently
\[
 0\leq\lambda_\tau\leq r_\tau(v),\qquad
 \sum_{\tau\in E}\lambda_\tau\geq1 .
\]
The last inequality follows by counting the rows. Dividing
by \(g\) makes the \(|E|\) extra endpoints negligible. By \eqref{roomcapacity} we have
\(\lambda_\tau=r_\tau(v)\) for every type and
\(\sum_{\tau\in E} r_\tau(v)=1\).
Call any collection with nonnegative rooms and sum one
\emph{tight} at \(v\).

\paragraph{Choosing the direction.}
For every tight collection, record the following affine equations
at \(v\). Record all ties for the maximum in each coordinate.
Choose one maximizing type \(\tau_i\) per coordinate and use
\(Z_{\tau_i i}\) for \(B_i\). Record
\(\sum_{\tau\in E}r_\tau=1\) and record \(r_\tau=0\)
whenever \(r_\tau(v)=0\). These are equations from a fixed
finite rational list.

Suppose their common rank is less than \(d-1\). Choose a nonzero
integer vector \(q\) in the kernel of their linear parts, with
sign as in \eqref{displacement}. Use the collision already
described for this \(q\). For its tight collection put
\[
 b_i^*=s_{\tau_i}q_i,\qquad b^*=\sum_{i=2}^d b_i^*,
 \qquad \delta_\tau=s_\tau Q-b^* .
\]
The tie equations make \(b_i^*\) independent of the maximizer.
The other equations say precisely that
\begin{equation}\label{roomderivative}
 \sum_{\tau\in E}\delta_\tau=0,\qquad
 \delta_\tau=0\quad\text{if }r_\tau(v)=0 .
\end{equation}

\paragraph{Transferring the collision.}
Return from \(y'\) to \(y\) and replace every interval by
\[
 [\ell_\tau,u_\tau+\delta_\tau].
\]
No interval disappears. At zero room its length is unchanged,
and at positive room it tends to infinity. The total number of
rows is unchanged by \eqref{roomderivative}.

It remains to check the budgets exactly. Take \(b\) as the
coordinatewise maximum before the change. Its first coordinate
is taken at a lower endpoint and does not change. The second
coordinate of \(z\) at the upper endpoint changes by
\[
 s_\tau(mq_2-Q)+\delta_\tau=ms_\tau q_2-b^* .
\]
In coordinate \(i>2\) the change is \(ms_\tau q_i\).
A type strictly below the limiting maximum cannot become a
maximizer, since the changes are \(o(h)\). All types tied at
that maximum have the same change. Thus the new maxima in
coordinates \(2,\ldots,d\) increase by \(mb_2^*-b^*\) and
\(mb_i^*\) for \(i>2\), respectively. At the upper endpoint the
first count increases by \(m\delta_\tau\). The sum of the other
counts changes by \(m(b^*-s_\tau Q)=-m\delta_\tau\).
This cancellation explains the correction \(-Qe_2\) in
\eqref{displacement}.

The upper endpoint uses the most places, since each step of
\(c_2\) costs \(m-1\). Every new row therefore fits. The common
sum is the dot product of the new maximum vector with \(w\).
The rows remain distinct by uniqueness of the carries in
\eqref{basis}. The new intervals need not contain the original
zero row, since the maximum vector itself gives a common sum.
This gives a collision for the true choice, which is impossible.
The equations have full rank. Their finitely many possible
full-rank subsystems give the asserted rational list.
\end{proof}

\subsection{Reading off the slopes}\label{slopes}

Put \(P=P_k\), \(M=gP\), and \(H=g^2H_k\). The indices of
\eqref{sample} have a useful rectangular arrangement given by
\[
 r=gj-a,\qquad 1\leq j\leq P,\quad 1\leq a\leq g .
\]
Indeed, \(h_r=g(H_k g+j)-a\). To follow the class through \(h_r\)
we keep \(g,a\) fixed and increase \(m=H_k g+j\) in steps of \(P\).

\begin{lemma}\label{affinejump}
For each fixed \(j\) the jumps \(J_i(gj-a)\), \(2\leq i\leq k\),
are rational affine functions of \((g,a)\) on a common finite
partition given by linear inequalities and fixed congruences.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{splitgraph} to the top digit of \(w_i\). Take steps
in \(m\) of a fixed multiple of \(P\) divisible by all the moduli
in its finite description. For fixed \(g,a\), a linear inequality
with a nonzero coefficient of \(m\) eventually has the truth value
given by the sign of that coefficient. The other inequalities
involve only \(g,a\). The congruences reduce to congruences in
\(g,a\) by substituting the starting value \(H_k g+j\).
We thus obtain the stated partition.

Along the resulting progression the upper part \(Y\) of the digit
is affine in \(m,g,a\) for all large \(m\). Since \(0\leq Y\leq g\),
its coefficient of \(m\) vanishes. Write \(\lambda\) for the
coefficient of \(m\) in the lower part \(Z\). Then the slope
of \(mY+Z\) in \(m\) is \(Y+\lambda\). By the proof of
Theorem~\ref{main} the digit is affine on the entire original
progression. Its increment for a step of \(P\) is therefore
\(P(Y+\lambda)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{multiplicities}]
For each \(j\) use the partition in Lemma~\ref{affinejump}.
Split \(g,a\) into residue classes to settle the congruences.
At fixed \(g\) each piece now consists of one arithmetic
progression of possible \(a\)'s in an interval, possibly empty.
After a further residue split in \(g\), rounding the endpoints
to the progression gives affine bounds. The order of finitely
many such bounds stabilizes for large \(g\). Thus the number of
entries on a piece is eventually constant or grows linearly in
\(g\).

On a piece of growing length, write one of the jumps for
\(i\geq3\) as
\[
 J_i(gj-a)=P(\alpha_i g+\theta_i a+\beta_i).
\]
Here \(P=P_k\). The limits of \(a/g\) fill a nondegenerate
interval. For each pair \(g,a\) take \(m\) sufficiently large
along the chosen progression that the divided top digit is
within \(1/g\) of \(J_i/(gP)\). This is possible by the digit
formula in Theorem~\ref{main}. If \(\theta_i\neq0\), the
divided digit would have an interval of subsequential limits,
contrary to Lemma~\ref{rigid}. Thus \(\theta_i=0\).
On a piece of constant length each allowed \(a\) is itself
affine in \(g\), giving the same form after substitution.

Since \(J_2=P\), the products in Corollary~\ref{limits}
now give exactly the first expression in \eqref{limitsplit}.
Two such rational functions either agree identically or agree
only finitely often. Combine the identical entries and divide
their total number of residue classes, affine in \(g\), by
\(gP\). This gives the stated frequencies. All the partitions
and comparisons are effective.
\end{proof}

The same description gives more than the number of limits.
For every nonnegative integer \(p\), the sum
\[
 \sum_{r=0}^{gP-1}\left(\prod_{i=2}^k J_i(r)\right)^p
\]
is eventually quasipolynomial in \(g\), with a common period
independent of \(p\). Indeed, sum powers of a polynomial over the
progressions in the proof. Each has affine endpoints on the chosen
residue classes. Since \(J_2=P\) and \(0<J_i\leq gP\) by the top
digit bounds, the degree is at most \(1+p(k-2)\).

\section{Two possibilities for the fifth term}\label{twoforms}

We look more closely at the fifth term. Its quotient on division by
\(w_4\) will follow the same rule in the two cases below. The next
two quotients follow different rules. To see why this matters, consider
a representation that uses one copy of \(w_5\). When we replace
it by smaller terms, these quotients tell us how many of each
smaller term to put back.

\begin{theorem}\label{firstosc}
For sufficiently large \(g\) the first positive position at
which \(w_i(h)/h^{i-1}\) fails to converge as \(h\to\infty\)
is six. Call an order \(h\) exceptional if
\[
 \begin{cases}
 h\equiv-1,-2,-3\pmod g,&g\text{ even},\\
 h\equiv-1\pmod{2g},&g\text{ odd}.
 \end{cases}
\]
There is an absolute constant \(C\) such that, for \(h>Cg^2\),
\begin{equation}\label{clusters}
 \frac{g w_6(h)}{h^5}=
 \begin{cases}
 1/16+O(1/g),&h\text{ ordinary},\\
 7/96+O(1/g),&h\text{ exceptional}.
 \end{cases}
\end{equation}
Here ordinary means that the order is outside the exceptional
classes. For each sufficiently large \(g\) every limit point in
\eqref{clusters} is the indicated constant plus \(b/g\), where
\(b\) belongs to a fixed finite set of rational numbers. The number
of distinct limit points is eventually periodic in \(g\).
\end{theorem}

We first prove the two limits in the range
\begin{equation}\label{jointlimit}
 h=gm-a,\qquad 1\leq a\leq g,\qquad
 g\to\infty,\qquad m/g\to\infty .
\end{equation}
There is no restriction on how \(a\) varies with \(g\).
All limits and assertions for large parameters in this section
refer to \eqref{jointlimit}. The quantitative conclusions will
follow at the end of Section~\ref{sixth}.

Write \(g=2r+\eta,\ m=2M+\mu\), with
\(\eta,\mu\in\{0,1\}\). Set
\[
 N=\lfloor gm/2\rfloor=rm+\eta M,\qquad T_0=h-N.
\]
Use \(Q,U,A\) from Theorem~\ref{fourformula}, so that
\[
 A=\max\{1,\eta M+\lfloor(a+\eta\mu)/2\rfloor\},\quad
 B=h-g-a+2,\qquad D=U-g+1.
\]
The old weights after \(1\) are \(m,\ a+Bm,\ A+Dm+Qw_3\).
For a trial \(X\) with canonical digits \(V\) write
\[
 V=(c,P,R,T),\qquad X=c+Pm+Rw_3+Tw_4.
\]
In particular \(0\leq c<m,\ 0\leq P\leq B,\ 0\leq R\leq Q\).

\begin{lemma}\label{digitsfive}
For \(X=w_5\) we have \(T=T_0\) for all sufficiently large
parameters. Moreover,
\[
 (P/h,R/h)\longrightarrow
 \begin{cases}
 (1/3,1/6),&h\text{ ordinary},\\
 (3/4,1/4),&h\text{ exceptional}.
 \end{cases}
\]
\end{lemma}

The proof has three steps. We first find two short line segments
that contain all possible limits of the digit pair. We then count
representations on two strings exactly, keeping the endpoints.
Finally we construct trials that attain the smallest possible
\(T\) and approach the left endpoint in \(R/h\) of the appropriate
segment.

\subsection{Counting along a string}\label{room}

The old relations are
\[
 K_2=(m,-1,0,0),\quad K_3=(a,B,-1,0),\quad
 K_4=(A,D,Q,-1).
\]
In a family of \(g+1\) equal sums, cancel the common copies of
\(X\). Let \(b\) be the largest remaining number of copies.
Layer \(s\) uses \(b-s\) copies, \(0\leq s\leq b\). Both extreme
layers occur and \(b\geq1\), since the old prefix is admissible.
Measured from the old part of a row in layer zero, the old counts
in layer \(s\) have the form
\begin{equation}\label{strrow}
 sV+iK_2+jK_3+kK_4,\qquad i,j,k\in\mathbb Z.
\end{equation}
After a common translation the counts must be nonnegative and
sum to at most \(h-b+s\). Fixing \(s,j,k\) gives a string. Its
allowable indices \(i\) form an interval.

Divide the counts by \(h\) and omit the first coordinate. If
\((P,R,T)/h\to(p,q,t)\) and \(b\) stays bounded, then the
limiting points after translation belong to the layers
\begin{equation}\label{planar}
 (x,y,z)+s(p,q,t)+(\Lambda,0),\qquad
 \Lambda=\mathbb Z^2+\mathbb Z(1/2,1/2).
\end{equation}
Indeed \(gK_2/h,K_3/h,K_4/h\) tend to independent vectors.
Bounded count differences after division give \(i=O(g)\) and
\(j,k=O(1)\), so \(i/h\to0\). Pass to a subsequence where the
occupied strings are fixed and the translation converges. Every
occupied point \((x',y',z')\) has nonnegative coordinates with
sum at most one. Its \emph{room} is the length available to
the first coordinate,
\[
 (1-x'-y'-z')_+,\qquad u_+=\max(u,0).
\]
Consecutive first coordinates differ by \(m/h\sim1/g\). Thus a
string contributes at most \(g\) times its limiting room plus
\(o(g)\) rows. A collision requires total room at least one.
We may decrease \(z\) to zero since layer zero occurs.

Conversely, suppose a finite selection of nonnegative points
of \eqref{planar} has total room strictly above one. Move each
coordinate of the common translate up slightly, retaining the
strict inequality. Take \(b\) to be the largest layer used.
Use the prescribed multiples of \(K_3,K_4\) and round the common
translation to the count grid. On each string use all first
coordinates between zero and \(h\) times a slightly reduced room.
This requires \(i=O(g)\), which affects the second divided
coordinate by \(O(g/h)=o(1)\). The small margins absorb this
change, the other approximation errors, and the \(b-s\) copies
of \(X\). We obtain more than \(g\) representations of one sum.
This strict test uses only finitely many layers, even if the
maximum number of possible layers is unbounded.

\subsection{The two segments}\label{segments}

For \(X=w_5\), Theorem~\ref{five} gives \(T/h\to1/2\).
Two points of layers zero and one can be translated to have
coordinatewise minima zero. The sum of their coordinate sums
is then their distance in the sum norm. A distance less than one
would give total room greater than one. Thus
\[
 {\rm dist}_1((p,q),\Lambda)\geq1/2 .
\]
The map \((x,y)\mapsto(x+y,x-y)\) takes the sum norm to the
maximum norm and \(\Lambda\) onto \(\mathbb Z^2\). Equality is
necessary. In the rectangle \(0\leq p\leq1,\ 0\leq q\leq1/2\)
one of \(p+q,p-q\) must be a half-integer. The possibilities,
with the bounds on \(q\) proved below, are
\begin{equation}\label{segmentslist}
\begin{array}{lll}
 {\rm I} & p=1/2-q, & 1/6\leq q\leq1/3,\\
 {\rm II}& p=1/2+q, & 1/4\leq q\leq3/8 .
\end{array}
\end{equation}

Write the horizontal points of the first layer as
\((u+i/2,v+j/2)\), where \(0\leq u,v<1/2\) and \(i+j\) has
a prescribed parity. Here and below the first layer is layer
zero. Put \(d=u+v\). In layer zero the total room is \(1-d\)
for even parity and \(2(1/2-d)_+\) for odd parity. A point of
layer one with positive room must have both coordinates below
\(1/2\). Hence there is at most one such point.

In case I with even parity, subtracting no half units from
\((u+p,v+q)\) gives zero room in layer one. Subtracting two
requires \(u\geq q,\ v\geq p\) and gives total room \(2(1-d)\)
in the two layers. With odd parity one subtraction requires
\(u\geq q\) or \(v\geq p\). When layer one has positive room,
the total is \(3(1/2-d)\). Taking \((u,v)=(q,0)\) and \((0,p)\)
gives \(q,p\geq1/6\). The same test excludes the endpoints
\(q=0,1/2\) by taking \(u=v=0\) with odd parity.

In case II put \(s=1/2-q\). After reducing the first coordinate
by \(1/2\), the offset is \((q,q)\) with parity reversed.
For even original parity a positive contribution requires
\(u\geq s\) or \(v\geq s\) and adds \(2s-d\) to \(1-d\).
For odd original parity take \(u=v=0\). Layer zero already
contributes one, so \((1/2-2q)_+=0\). Taking \(u=v=s\) now
gives total room \(4q-1/2\), forcing \(q\leq3/8\).
For general \(u,v\) the only possible positive contribution in
this parity when \(q>1/4\) requires \(u,v\geq s\) and gives
room \(3/2-2q-d\) in layer one.

We record the equality cases for later use. With \(q\) strictly
inside the indicated ranges, total room at least one and both
layers present require even parity and
\begin{equation}\label{equalityrooms}
 \begin{array}{c|cc}
 {\rm I}&(u,v)=(0,0)&(u,v)=(q,p)\\
 {\rm II}&(u,v)=(0,s)&(u,v)=(s,0).
 \end{array}
\end{equation}
Indeed the preceding sums give just these possibilities with
positive room in layer one, apart from \((0,0)\) in I. If
layer one has only zero room, layer zero requires \(u=v=0\).
The minimum sum in layer one then exceeds \(1/2\) in both
odd cases and in the even case II. At each nonzero pair in
\eqref{equalityrooms} there is just one possible string in
each layer, including the boundary.

\subsection{Two exact tests in case I}\label{ipair}

We now return to integer counts. To find a collision on two
strings, take \(\ell+1\) and \(n+1\) consecutive rows with
\(\ell+n=g-1\). Start each string at its least first coordinate.
Given the difference of the two starting rows, translate them
just enough to make every count nonnegative throughout. A step
by \(K_2\) adds \(m-1\) to the count sum, so we need only check
the last row of each string against its budget. Conversely, when
a collision uses exactly two strings we can select consecutive
rows in this way, since each string is an interval.

First suppose \(X\) is admissible and its limiting digits are
in case I. Put \(S=P+R\). We claim
\begin{equation}\label{originbound}
 S\geq h-T-g+1+\mathbf 1_{c=0}.
\end{equation}
Here are the representations if this fails. A row with one \(X\)
has old counts \(u+iK_2\). Use the following origins and indices,
together with the single old row \(u+V\) without \(X\).
\[
\begin{array}{c|c|c}
 c&u&i\\ \hline
 0,1 &(0,g-1,0,0)&0,\ldots,g-1\\
 c\geq a+1&(-c,g,0,0)&1,\ldots,g\\
 2\leq c\leq a&(-c,g-1,1,0)&1,\ldots,g-1
\end{array}
\]
In the last line add the row \(u+K_3\) with one \(X\). Its old
counts sum to \(h-c+1\leq h-1\). In every line the indicated
rows fit. For instance, in the middle line the last row with
\(X\) uses \(gm-c+1\leq h\) places.

Next take starting rows with difference \(V-K_4+kK_2\), the row
without \(X\) minus the one with \(X\). Write \(e=c-A\). The two
budgets are
\begin{equation}\label{ibudget}
 S\geq1+\ell(m-2)+k+(-e-km)_+,\qquad
 T+1+nm+(e+km)_+\leq h.
\end{equation}
Indeed \(P-D\) and \(R-Q\) are negative by fixed fractions of \(h\).
The starting row with \(X\) therefore needs second and third
counts \(D-P+k+n\) and \(Q-R\). Its first count must be at least
\((-e-km)_+\). The starting row without \(X\) then has counts
\(((e+km)_+,n,0,T+1)\). Here \(k=O(g)\), as holds for any
actual pair, and bounded \(k\) will suffice for our constructions.

If \(g\) is even and \(T<T_0\), take \(\ell=r-1,n=r\).
Choose \(k=-1\) if \(e>0\) and \(k=0\) otherwise. Then
\(k+(-e-km)_+\leq m-1\) and \((e+km)_+=0\).
Both inequalities in \eqref{ibudget} follow from
\eqref{originbound} and \(h-T\geq rm+1\). If \(T=T_0\)
and \(A=1\), take \(\ell=r,n=r-1,k=0\). The extra cost
in the first inequality is \(\mathbf 1_{c=0}\), so again both
hold. This excludes case I at \(T=T_0\) for \(a=1,2,3\).

If \(g\) is odd and \(T<T_0\), take \(\ell=n=r\). Now
\(h-T-1-rm\geq M\) and \(e\leq M-1\). Choose \(k=1\) for
\(e<-M\), and \(k=0\) otherwise. Both extra costs in
\eqref{ibudget} are at most \(M\), so \eqref{originbound}
again gives a collision. If \(T=T_0\) and \(A=M\), then \(a=1\)
and \(m=2M\). We have \(h-T-1-rm=M-1\).
Use \(\ell=n=r,k=0\). The first extra cost is at most
\(M-1+\mathbf 1_{c=0}\) and the second at most \(M-1\).

We have proved \(T\geq T_0\) in case I, with strict inequality
at every exceptional order.

\subsection{Two exact tests in case II}\label{iipair}

This time \(P-D>0\) and \(R-Q<0\), both of order \(h\).
We can place the second string on either side of the first.
Define quotients and remainders by
\[
 U-1+R=\alpha m+J,\qquad h-T-R-1=\beta m+H,\qquad
 0\leq J,H<m .
\]
Both quotients lie strictly between \(0\) and \(g-1\) for large
parameters, by \eqref{segmentslist}. Put \(e=c-A,\ f=c-a\).

For difference \(V-K_4+kK_2\) the budgets are
\begin{equation}\label{case4}
\begin{aligned}
 1+\ell m+Q-R+(-e-km)_+ &\leq h,\\
 T+1+P-D+\ell+n(m-1)+(e+km)_+-k &\leq h.
\end{aligned}
\end{equation}
For difference \(V-K_3+kK_2\) they are
\begin{equation}\label{case3}
\begin{aligned}
 T+R+1+nm+(f+km)_+ &\leq h,\\
 1+B-P+n+\ell(m-1)+(-f-km)_++k &\leq h .
\end{aligned}
\end{equation}
In \eqref{case4} the row with \(X\) starts with \(\ell\) copies
of \(m\), since the second count increases on passing to the other
string. In \eqref{case3} the row without \(X\) starts with \(n\)
copies of \(m\). This gives the displayed tests by taking the
remaining counts as small as possible.

Take \(\ell=\alpha\) in \eqref{case4} and \(n=\beta\)
in \eqref{case3}. Subject to the first budget in each, the least
extra costs in the second budgets are
\[
 \psi=\min_{e+km\geq-J}\big((e+km)_+-k\big),\qquad
 \phi=\min_{f+km\leq H}\big((-f-km)_++k\big).
\]
Only \(k=-1,0,1\) need be considered, since \(|e|,|f|<m\).
Both costs are at most \(m-2\). For instance, if \(e\geq0\)
use \(k=0\) and \(e\leq m-2\). If \(e<0\) use \(k=1\).
The argument for \(\phi\) reverses the signs.

Suppose the trial is admissible and \(T<T_0\). Put
\(\sigma=\alpha+\beta-(g-1)\) and \(v=U-T\). Both second budgets
must fail by at least one. Adding them eliminates \(P\), while
adding the dividends eliminates \(R\). We obtain
\begin{equation}\label{costbounds}
 \psi+\phi\geq m-1+v+\sigma(m-2),\qquad
 J+H=m-a-2+v-\sigma m.
\end{equation}
Here \(v\geq 1+\lfloor(a-\eta\mu)/2\rfloor\).
The first inequality excludes \(\sigma\geq1\), and the second
excludes \(\sigma\leq-2\).

Suppose first that \(\sigma=0\) and \(g\) is even.
Then \(A\leq a\). The three choices of shift give the bounds
\[
\begin{array}{c|cc}
 &\psi&\phi\\\hline
 c\leq A&m+c-A-1&a-c\\
 A<c<a&c-A&a-c\\
 c\geq a&c-A&m-c+a-1 .
\end{array}
\]
Thus \(\psi+\phi\leq m+a-A-1\). We need \(v\leq a-A\),
which is possible only for odd \(a\geq3\) with \(v=a-A=A+1\).
Equality must then hold in both bounds of an outer row.
For \(c\leq A\) this requires \(J<A-c,\ H<m+c-a\).
Otherwise \(k=0\) improves the first cost or \(k=1\) the
second. For \(c\geq a\) it requires \(J<m-c+A,\ H<c-a\),
by trying \(k=-1\) and \(k=0\), respectively. Either way
\[
 J+H\leq m+A-a-2<m-A-2,
\]
contrary to \eqref{costbounds}.

For \(\sigma=0\) and odd \(g\), we have \(A>a\).
If \(c\leq a\) or \(c\geq A\), the corresponding outer row
still applies and gives \(\psi+\phi\leq m+a-A-1\).
For \(a<c<A\), both costs can be positive only if
\(J<A-c\) and \(H<c-a\). But \(J+H\geq m-a-1>A-a\).
One cost vanishes and the other is at most \(m-2\), again
too small.

Finally suppose \(\sigma=-1\). Put \(j=m-1-J,\ k'=m-1-H\).
Now \eqref{costbounds} requires
\[
 j+k'=a-v,\qquad \psi+\phi\geq v+1.
\]
In fact \(\psi\leq\max(1,j)\) and \(\phi\leq\max(1,k')\).
For example, if \(e\geq j+1\) use shift \(-1\). For
\(-J\leq e\leq j\) use zero, and for \(e<-J\) use one.
Reverse the signs for the other bound. If \(g\) is even then
\(a-v<v\). For \(j+k'\geq1\) the sum of the costs is at most
\(a-v+1\), a contradiction. For \(j=k'=0\) it is at most two,
leaving only \(a=v=1\). In that case \(e=f\) and one cost
vanishes. For odd \(g\) we have \(a-v\leq v\). Also
\(J,H\geq m-1-a\), so \(\psi=0\) for \(c\leq A\)
and \(\phi=0\) for \(c\geq a\). These ranges cover all \(c\),
giving a sum at most \(\max(1,a-v)\leq v\).
This proves \(T\geq T_0\) in case II.

\subsection{Trials attaining the bound}\label{realize}

We give admissible trials with \(T=T_0\) for both kinds of order.
For an ordinary order choose a fixed \(1/6<\rho<1/4\) and take
\begin{equation}\label{ordinarytrial}
 c=\begin{cases}1,&g\text{ even},\\ A-M,&g\text{ odd},\end{cases}
 \qquad R=\lfloor\rho h\rfloor,\qquad P=N-g+1-R.
\end{equation}
Here \(1\leq c\leq a,\ c\leq A\), and in the even case \(A\geq2\).
For an exceptional order choose \(1/4<\rho<3/8\).
Put \(i=\lfloor\rho g\rfloor\) and take
\begin{equation}\label{exceptiontrial}
\begin{aligned}
 c&=\eta(M+1),\\
 R&=im+\lceil a/2\rceil+1+\eta(M-1),\\
 P&=(r+i+\eta)m-g+1-2i-2\eta .
\end{aligned}
\end{equation}
Both trials are canonical for large parameters, since the middle
digits are strictly inside their ranges. Their limits are in I and
II, respectively, with \(q=\rho\).

Suppose there are failures along a sequence in \eqref{jointlimit}.
Pass to a subsequence with convergent translations. Since
\(X/(hw_4)\to1/2\), we have \(b\leq2\). If \(b=2\), layer two
must have both horizontal coordinates zero in the limit, since it
has height one. Layers one and zero then have horizontal offsets
\(-(p,q)\) and \(-2(p,q)\) modulo \(\Lambda\). In case I the
least nonnegative coordinate sums for these offsets are \(1/2\)
and \(1\), respectively. In II they are \(3/2-2\rho\)
and \(2-4\rho\). In both cases the total room is below one.
Thus \(b=1\). Only the pairs in \eqref{equalityrooms} need to
be checked.

\paragraph{Ordinary orders.}
At \((u,v)=(q,p)\) the only two strings have difference
\(V-K_4+kK_2\). In \eqref{ibudget} we have \(S=N-g+1\).
For even \(g\), \(n\leq r-1\), forcing \(\ell\geq r\).
Since \(-m<e=1-A<0\), the first extra cost is at least one.
This would require \(S\geq N-g+2\). For odd \(g\) we have
\(e=-M,\ n\leq r\). At \(n=r\) the second budget forces
\(k\leq0\), so the first extra cost is at least \(M\).
For \(n<r\) the cost is at least one and \(\ell\geq r+1\).
Again the first budget fails.

At \((u,v)=(0,0)\) we must count the strings on the boundary
as well. Take any row without \(X\) and subtract \(V\) from
its counts, obtaining \(u=(u_1,u_2,u_3,u_4)\). Then
\[
 u_1\geq-c,\qquad \sum u_i\leq g-1-c .
\]
The string \(u+iK_2\) with one \(X\) must occur, since it
supplies all the limiting room. In particular \(u_3,u_4\geq0\).
A negative index \(-j\) would force \(u_1\geq jm,\ u_2\geq-j\),
contradicting the sum bound. Hence \(u_2\geq0\) and
\(u_1\leq g-1-c\). There is only one row without \(X\).
Its first count is at most \(g-1<m\), and increasing it by \(m\)
would cost \(m-1\) places with at most \(g-1\) free.

The string through \(u\) contributes at most
\[
 u_2+1-\mathbf 1_{u_1<0}\leq g-1-u_3-u_4
\]
rows. The only other possible offsets before adding multiples
of \(K_2\) are \(K_3,K_4,2K_4-K_3\), corresponding to the
three nonzero points of \(\Lambda\) on the edge \(x+y=1\)
in the first quadrant. The last would give third count
\(u_3+2Q+1>h\). The first requires \(u_3\geq1\), and the
second \(u_4\geq1\). Each supplies at most one row. Indeed,
the initial first count is between zero and \(m-1\) by
\eqref{ordinarytrial}, and the count sum is at least \(h-O(g)\).
Here \(m/g\to\infty\). The total is at most \(g\).

\paragraph{Exceptional orders.}
At \((0,1/2-q)\) the only two strings have difference as in
\eqref{case4}. At \((1/2-q,0)\) use \eqref{case3}. In both
parities we have
\[
 \alpha=r+i,\qquad\beta=r-i-1.
\]
The first budgets require \(\ell\leq\alpha\) in \eqref{case4}
and \(n\leq\beta\) in \eqref{case3}. Decreasing either index by
one increases the corresponding second budget, before its extra
cost, by \(m-2\).

For even \(g\), put \(d=\lceil a/2\rceil\).
Here \(J=0,\ H=m-d-2,\ e=-1,\ f=-a\).
At \(\ell=\alpha\) the first budget in \eqref{case4} requires
\(k\geq1\), so the extra cost is at least \(m-2\). The second
budget needs at least \(h+2+d-m+(m-2)>h\) places. For
\(\ell<\alpha\) the same lower bound holds since the cost
is nonnegative. At \(n=\beta\) the first budget in \eqref{case3}
requires \(k\leq0\) since \(H<m-a\) for \(a=1,2,3\).
The extra cost is at least \(a\). This gives at least
\(h+1-a+a=h+1\) places. Decreasing \(n\) cannot help, since
\(m-2>a\).

For odd \(g\) we have \(a=1,\ m=2M\), and
\(J=m-1,\ H=m-2,\ e=1,\ f=M\).
The extra costs in \eqref{case4} and \eqref{case3} are at least
one and zero, respectively, for every \(k\). Substituting
\(\ell=\alpha\) and \(n=\beta\) gives second budgets of at
least \(h+1\) in both cases. This finishes the admissibility
check.

\begin{proof}[Conclusion of the proof of Lemma~\ref{digitsfive}]
The two lower bounds and the two trials force \(T=T_0\).
Among trials with this quotient, the greedy choice minimizes
\(R\) first. For ordinary orders let \(\rho\) decrease to
\(1/6\) in \eqref{ordinarytrial}. By \eqref{segmentslist}
the only possible limit is the corresponding endpoint of I.
For exceptional orders we have excluded I at \(T=T_0\).
Let \(\rho\) decrease to \(1/4\) in \eqref{exceptiontrial}.
This gives the desired endpoint of II.
\end{proof}

\section{The first oscillation}\label{sixth}

The two pairs in Lemma~\ref{digitsfive} now enter as the last
generator of a three-dimensional lattice. Two points will give
the right answer in the ordinary case. We need a third point
to distinguish the exceptional case.

\subsection{The limiting problem}\label{sumroom}

Think of a layer indexed by \(j\) as fixing the number of copies
of the proposed term. Each copy consumes part of the available
space and shifts the possible remainders. The positive part in
\eqref{feasible} measures what is left at one lattice point.
We sum over layers because different numbers of copies can
represent the same integer.

Fix one kind of order in \eqref{jointlimit} and take the corresponding
pair \((p,q)\) in Lemma~\ref{digitsfive}. Put
\[
 L=\mathbb Z(1,0,0)+\mathbb Z(1/2,1/2,0)+\mathbb Z(p,q,1/2).
\]
For \(v\in\mathbb R^3,\ t\geq0\) call \((v,t)\) feasible if
\begin{equation}\label{feasible}
 \sum_{j\geq0}\ \sum_{\substack{x\in z+jv+L\\x\geq0}}
 (1-jt-\|x\|_1)_+\leq1\qquad\text{for every }z\in\mathbb R^3 .
\end{equation}
The inequality \(x\geq0\) is coordinatewise. The left side is
the total room from Section~\ref{room}, now with three horizontal
coordinates and with layer \(j\) at height \(jt\).

\begin{lemma}\label{minroom}
In the limit \eqref{jointlimit} within the chosen kind of order,
\(w_6/(hw_5)\) tends to the least feasible height \(t\).
\end{lemma}

\begin{proof}
Take any subsequential limit of the canonical digits of \(w_6\)
divided by \(h\). The first digit is negligible. Call the middle
three limits \(v\) and the last \(t\). The last digit before
scaling differs from \(w_6/w_5\) by less than one. The new relation
is \(K_5=(c,P,R,T,-1)\), using the digits of \(w_5\).
Together with \(gK_2,K_3,K_4\), after division by \(h\), it
gives an independent limiting system. Omitting the first coordinate
leaves precisely the three generators of \(L\), with a zero
height coordinate, and the zero vector.

If \eqref{feasible} fails, it fails on a finite selection, even
if \(t=0\). The construction in Section~\ref{room} gives a
collision. In detail, shift the common translate up slightly in
the three horizontal coordinates and the height coordinate,
retaining total room greater than one. Round to counts and use
the old relations for the prescribed offsets in \(L\).
The first-coordinate strings have spacing \(m/h\sim1/g\).
The \(O(g)\) steps on each change the second divided coordinate
by \(o(1)\), and all other offsets use fixed multipliers.
Thus the available rows exceed \(g\) for large parameters.
This proves feasibility of the limiting digits.

Conversely suppose \((v,t)\) is feasible with \(t>0\).
For small \(\epsilon>0\) take a trial with integer coefficients
obtained by multiplying
\[
 \big(0,v-\epsilon(1,1,1),t+4\epsilon\big)
\]
by \(h\) and rounding. These coefficients need not be canonical.
Even a negative coefficient among the first four is harmless.
The contribution of these four divided by \(hw_5\) is \(O(1/h)\),
so the trial exceeds \(w_5\) for large parameters.

If such trials fail on a subsequence, the maximum number \(b\)
of copies after cancellation is bounded, since a sum without the
trial is at most \(hw_5\). As in \eqref{strrow}, the multipliers
other than that of \(K_2\) are bounded, so we can fix the occupied
strings and pass to a limiting translation. The count of first
coordinates forces total room at least one. Set the translating
height to zero, which can only increase the room. At least one
occupied string has \(j>0\), even if its room is zero. Restoring
\((v,t)\) increases its horizontal coordinates by \(j\epsilon\)
each, and decreases its height by \(4j\epsilon\). Its room
increases by \(j\epsilon\). Every other room is nondecreasing.
This contradicts \eqref{feasible}.

Every feasible height is positive by the distance bound just
below. Letting \(\epsilon\) decrease to zero proves the lemma.
\end{proof}

\subsection{Why three points matter}\label{thirdpoint}

As before, two points give the necessary condition
\begin{equation}\label{pairtest}
 {\rm dist}_1(jv,L)+jt\geq1\qquad(j\geq1).
\end{equation}
Translate the two points so their coordinatewise minima are zero.
Their rooms before truncation then sum to two minus the left side.
Every point is within \(3/4\) of \(L\) in the sum norm. First
round its third coordinate to the nearest half-integer, then
use the planar covering radius \(1/2\) of \(\Lambda\).
Thus \(t\geq1/4\).

Write \(v=(x,y,z)\) with \(0\leq z\leq1/2\), reducing modulo
\(L\). Put \(s=x+y,\ d=x-y\), each taken modulo one.
Write \(\|u\|\) for distance to the nearest integer. The distance
to the points of \(L\) with third coordinate \(k/2\) is
\begin{equation}\label{distance}
 |z-k/2|+\max\{\|s-k(p+q)\|,\|d-k(p-q)\|\}.
\end{equation}
This is the same change of coordinates as in Section~\ref{segments}.

For \((p,q)=(1/3,1/6)\), equality \(t=1/4\) requires \(z=1/4\).
The maxima in \eqref{distance} for \(k=0,1\) must both equal
\(1/2\). Thus \((s,d)\) equals \((0,1/2)\) or \((1/2,2/3)\)
modulo one. In the latter case \(v\) is equivalent to
\((7,-1,3)/12\). Take the layer-zero points
\((0,0,6)/12,\ (2,4,0)/12\) and the layer-two point zero.
They satisfy the indicated coset conditions and give total room
\(3/2\). This leaves only \((9,3,3)/12\).

Now let \((p,q)=(3/4,1/4)\). Suppose that \(t=1/4+\delta\)
is feasible with \(0\leq\delta\leq1/24\).
Write \(z=1/4+\zeta\) and choose \(s=1/2+\sigma\) modulo one
with \(|\sigma|\leq1/2\). Applying \eqref{pairtest}
to \(v\) in planes zero and one gives \(|\zeta|\leq\delta\) and
\[
 \max\{\|s\|,\|d\|\}\geq1/2-\delta-\zeta,\qquad
 \max\{\|s\|,1/2-\|d\|\}\geq1/2-\delta+\zeta .
\]
The two terms involving \(d\) sum to \(1/2\) and cannot both
reach their lower bounds. Hence \(|\sigma|\leq\delta+|\zeta|\).
Apply \eqref{pairtest} to \(2v\) in plane one. Since
\(\|2s\|\leq4\delta<1/2-2\delta-2|\zeta|\), we have
\(\|2d\|\leq2(\delta+|\zeta|)\).
Thus \(d\) lies within \(\delta+|\zeta|\) of either an integer
or a nonintegral half-integer.

In the half-integer case, after changing representatives, write
\[
 v=(1/2+u,w,1/4+\zeta),\qquad |u|+|w|\leq\delta+|\zeta|.
\]
We used \(|u|+|w|=\max\{|u+w|,|u-w|\}\).
Take two points \((1/2,0,0),(0,1/2,0)\) of layer zero and
the point \((u,w,1/4+\zeta)\) of layer one. With
\(x_-=\max(-x,0)\), translate by \((u_-,w_-,0)\).
Their rooms before truncation exceed one in total by
\[
 1/2-\delta-\zeta-u-w-3(u_-+w_-)
 \geq 1/2-6\delta>0,
\]
which is impossible.

In the integer case write
\[
 v=(1/4+u,1/4+w,1/4+\zeta),\qquad
 u+w=\sigma,\quad |u|+|w|\leq\delta+|\zeta|.
\]
Now the condition in plane zero forces \(|\sigma|\leq\delta+\zeta\).
Take the three points
\[
 \underbrace{(1/2,0,1/4),\quad(0,1/2,1/4)}_{\text{layer zero}},
 \qquad \underbrace{(u,w,\zeta)}_{\text{layer one}}.
\]
They are compatible since \((3/4,1/4,1/2)\) and
\((1/4,3/4,1/2)\) belong to \(L\).
Translate by \((u_-,w_-,-\zeta)\). The sum of the three rooms
before truncation cannot exceed one. This gives
\[
 \begin{aligned}
 1/4 &\leq \delta+\sigma+3(u_-+w_-)-2\zeta\\
     &=\delta+\tfrac32(|u|+|w|)-\tfrac12\sigma-2\zeta\\
     &\leq3\delta+\tfrac32(|\zeta|-\zeta)\leq6\delta .
 \end{aligned}
\]
Consequently \(t\geq7/24\). Equality forces \(\zeta=-\delta\),
\(\sigma=0\) and \(|u|+|w|=2\delta\), giving
\((7,5,5)/24\) or its image under exchange of the first two
coordinates.

\subsection{A finite sum for the upper bounds}\label{cosets}

We verify \eqref{feasible} at the two proposed heights. Multiply
all coordinates by \(n\) as in the table. All offsets are now
integral, so rounding each coordinate of the translated origin
down preserves every contributing point and can only increase
its room. It suffices to compare integer translates modulo \(nL\).
Write \((P,Q)=(np,nq),\ (a,b,c)=nv,\ H=nt\) in this calculation.
\[
\begin{array}{c|c|c|c|r|r|r}
 n&(P,Q)&(a,b,c)&H&
 \text{nonempty cosets}&\text{maximum}&\text{ties}\\ \hline
 12&(4,2)&(9,3,3)&3&357&12&15\\
 24&(18,6)&(7,5,5)&7&2629&24&9
\end{array}
\]
For example, in the first line a point of layer two with scaled
coordinates \((1,0,2)\) contributes \(12-6-3=3\). We give this
amount to the coset of \((1,0,2)-2(9,3,3)\). Each point
contributes to exactly one coset in this way. For completeness,
the following Python code gives the last three columns. The
function \texttt{divmod} returns a quotient and a nonnegative
remainder. We reduce the third coordinate first, then the second,
and finally the first.
\begin{verbatim}
def count(n,P,Q,a,b,c,H):
    total = {}
    for j in range((n-1)//H+1):
        for z in range(n-j*H):
            k,Z = divmod(z-j*c,n//2)
            for y in range(n-j*H-z):
                l,Y = divmod(y-j*b-k*Q,n//2)
                for x in range(n-j*H-z-y):
                    _,X = divmod(x-j*a-k*P-l*(n//2),n)
                    key = (X,Y,Z)
                    r = n-j*H-z-y-x
                    total[key] = total.get(key,0)+r
    vals = list(total.values())
    return len(vals),max(vals),vals.count(max(vals))
\end{verbatim}
In each line the maximum is \(n\), which proves feasibility.
Exchange of the first two coordinates preserves the second lattice.
By Lemma~\ref{minroom} and the lower bounds,
\begin{equation}\label{ratiosix}
 \frac{w_6}{h w_5}\longrightarrow
 \begin{cases}
 1/4,&h\text{ ordinary},\\
 7/24,&h\text{ exceptional}
 \end{cases}
 \quad\text{in the joint limit.}
\end{equation}
Multiplying by \(g w_5/h^4\to1/4\) gives the two limiting constants
in \eqref{clusters}.

\subsection{From the joint limit to fixed multiplicities}\label{quantitative}

\begin{proof}[Conclusion of the proof of Theorem~\ref{firstosc}]
If convergence at six held for arbitrarily large fixed \(g\), choose
such \(g\) tending to infinity. For each choose an even \(m>g^2\)
so large that \(g w_6/h^5\) at \(gm-1\) and \(gm-4\) differs
by less than \(1/g\). The former order is exceptional, the latter
ordinary. This contradicts \eqref{ratiosix}. The earlier terms
converge after normalization by Theorems~\ref{fourformula}
and~\ref{five}.

To obtain the error term, take the top digit \(Y\) of \(w_6\).
By Lemma~\ref{splitgraph} and the argument following its proof,
for \(m\) larger than a fixed multiple of \(g\) each piece gives
\[
 Y=m(\alpha g+\beta a+\gamma)+O(g)
\]
with fixed rational coefficients. Indeed, the upper part in
\eqref{split} is affine in \(g,a\) and the lower part is affine
in \(g,a,m\). The pieces are specified by inequalities in \(g,a\)
and congruences in \(g,a,m\). Split them also by the two kinds
of order. As in Section~\ref{slopes}, after fixing the residues,
the possible \(a\)'s run between affine endpoints in an arithmetic
progression of fixed step. On each piece,
\[
 \frac{w_6}{h w_5}=\frac{\alpha g+\beta a+\gamma}{g}+O(g/h).
\]
Here the replacement of \(m\) by \(h/g\) costs \(O(g)\) in the
digit, and the digit itself differs from \(w_6/w_5\) by less
than one.

If the progression has length growing linearly in \(g\), take
its two endpoints and let \(m/g\) tend to infinity on each.
The limits in \eqref{ratiosix} agree for the two endpoints,
so \(\beta=0\). On a progression of bounded length, every
possible \(a\) is itself affine in \(g\) after splitting into
a finite number of cases. In either situation the displayed
main term is the appropriate limit in \eqref{ratiosix} plus
a fixed rational multiple of \(1/g\). There are only finitely
many pieces. Multiply by the estimate of Theorem~\ref{five}
and use \(g/h=O(1/g)\) to obtain \eqref{clusters}. At fixed
\(g\), the error of order \(g/h\) tends to zero, so the list
of possible corrections is exact for limit points.
Theorem~\ref{multiplicities} also gives the eventual periodicity
of the number of limit points.
\end{proof}

\begin{corollary}\label{rare}
For all sufficiently large \(g\), the set of \(h\) with
\(g w_6(h)/h^5>13/192\) has least eventual period
\(\lcm(2,g)\) and density \(3/g\) for even \(g\), \(1/(2g)\)
for odd \(g\). Furthermore,
\[
 g\left(\limsup_{h\to\infty}\frac{w_6(h)}{h^5}
          -\liminf_{h\to\infty}\frac{w_6(h)}{h^5}\right)
 =\frac1{96}+O(1/g).
\]
\end{corollary}

\begin{proof}
The cutoff is the midpoint of the two constants. By
\eqref{clusters} the set eventually consists of precisely the
exceptional orders. Each period has a single run of such orders,
of length three or one, so its starting class must be preserved
by any period. Both kinds occur infinitely often, giving the
last assertion.
\end{proof}

The higher values become rare as the multiplicity grows, but
the gap between the two groups persists on this scale.
One can see its origin by going back to the digits of \(w_5\). At the orders \(gm-4\) and \(gm-1\) for even
\(m\), the quotient \(T\) increases by just three. Yet the
number \(R\) of copies of \(w_3\), divided by \(h\), changes
from close to \(1/6\) to close to \(1/4\). Those copies
determine which triples can fit at the next step.

\section{One step further}\label{seventh}

Does the larger sixth term make the next term larger or smaller?
The ratio of successive terms is smaller on the exceptional
orders. The decrease in this ratio cancels only part of the
increase at six.

\begin{theorem}\label{nextosc}
For all sufficiently large \(g\) and \(h>C'g^2\), with an
absolute constant \(C'\), we have
\[
 \begin{array}{c|cc}
   & w_7/(hw_6)&g w_7/h^6\\ \hline
 \text{ordinary} &1/3+O(1/g)&32/1536+O(1/g)\\
 \text{exceptional} &5/16+O(1/g)&35/1536+O(1/g).
 \end{array}
\]
In particular, \(w_7/h^6\) also fails to converge at every
sufficiently large fixed multiplicity. Its number of limit
points is eventually periodic in \(g\).
\end{theorem}

We give a finite proof. The only computational steps are summing
integer lengths and eliminating four variables in systems of
strict linear inequalities. We describe both steps so that the
calculation can be repeated without the accompanying program.

\subsection{The two lattices}\label{twolattices}

At six the limiting horizontal vector was determined up to a
lattice translation and, in the exceptional case, exchange of
the first two coordinates. Translation of a new generator by
an old lattice vector leaves the enlarged lattice unchanged.
The exchange preserves the old lattice and the room in every
sum. Thus we have only two lattices to consider at seven.
Use the following integer scales \(n\). Each row in the right
column gives the generators of the scaled lattice \(D\) in
\(\mathbb R^4\), with trailing zeros omitted.
\begin{equation}\label{fourbases}
 \begin{array}{c|r|l}
 &n&\text{generators}\\ \hline
 \text{ordinary}&12&(12),\ (6,6),\ (4,2,6),\ (9,3,3,3)\\
 \text{exceptional}&24&(24),\ (12,12),\ (18,6,12),\ (7,5,5,7)
 \end{array}
\end{equation}
For \(y\in\mathbb R^4\) and \(a\geq0\), write
\[
 F_a(y)=\sum_{\substack{x\in y+D\\ x\geq0}}
                    (n-a-\|x\|_1)_+ .
\]
In the joint limit \eqref{jointlimit}, the ratio \(w_7/(hw_6)\)
tends to the least \(T/n\) for which some \(v\) satisfies
\begin{equation}\label{fourroom}
 \sum_{j\geq0}F_{jT}(z+jv)\leq n
 \qquad\text{for every }z\in\mathbb R^4 .
\end{equation}
Indeed, take a subsequence on which the divided digits through
seven have limits. The proof of Lemma~\ref{minroom} applies
with an extra independent generator, since the last horizontal
coordinate of that generator is positive. In the upper bound
decrease all four horizontal coordinates by \(\epsilon\) and
increase the height by \(5\epsilon\) before rounding. Positivity
of the minimum follows already by taking \(v\) modulo the lattice
and considering many layers of height zero. Two of their offsets
must be arbitrarily close, contrary to the two-point test
\eqref{pairtest}. The scaled lattice is therefore fixed within
each kind of order.

For the upper bounds, apply the coset sum of Section~\ref{cosets}
with four coordinates. In the second line double all coordinates
of the lattice in \eqref{fourbases} to keep the proposed offset
and height integral. The last column counts the cosets attaining
the maximum.
\[
\begin{array}{c|c|r|r|r|r}
 \text{scale}&\text{offset}&\text{height}&
 \text{nonempty cosets}&\text{maximum}&\text{ties}\\ \hline
 12&(8,0,5,1)&4&988&12&24\\
 48&(31,3,14,9)&15&226370&48&13
\end{array}
\]
For instance, the first offset gives \(w_7/(hw_6)\) at most
\(4/12\) in the limit.

\subsection{One point in a later layer}\label{testlater}

For the lower bounds we need only points in layer zero and a
single point in layer \(j\), for \(j=1\) or \(2\). Place this
point at \(e\geq0\). The translate of layer zero is then
\(-jv+e+D\). By \eqref{fourroom},
\begin{equation}\label{directional}
 F_0(-jv+e)-\|e\|_1\leq jT .
\end{equation}
We show that \(T<4\) is impossible in the first lattice and
\(T<15/2\) impossible in the second, at the scales of
\eqref{fourbases}.

Write \(-jv=c+u\) modulo \(D\), where \(c\) is an integer
coset representative and \(0\leq u_i\leq1\).
There are \(1296\) or \(24192\) possible \(c\)'s, given by
the product of the four diagonal entries. We call the box
belonging to \(c\) a cell. For each integer coset \(b\),
list the positive lengths \(n-\|x\|_1\) at the nonnegative
integer points of \(b+D\). Let \(R_a(b)\) be the sum of the
largest \(a\) lengths, or \(-\infty\) if there are fewer than
\(a\), where \(a\geq1\).

Choose a subset \(S\) of the four coordinates. Choose an integer
vector \(k\) positive on \(S\) and zero elsewhere. In
\eqref{directional} put \(e_i=k_i-u_i\) on \(S\) and \(e_i=0\)
elsewhere. The layer-zero points from \(c+k+D\) acquire just
the fractions \(u_i\) outside \(S\). Their room, using the
\(a\) selected lengths, is at least
\(R_a(c+k)-a\sum_{i\notin S}u_i\). Consequently, if
\(T<\tau\), then
\begin{equation}\label{lengthcut}
 B_{S,a}(c)+\sum_{i\in S}u_i-a\sum_{i\notin S}u_i<j\tau,
 \qquad
 B_{S,a}(c)=\max_k\big(R_a(c+k)-\|k\|_1\big).
\end{equation}
For example, at \(S=\{1,2\}\) we move to the next integers in
the first two coordinates. A further move by one in either
coordinate pays one unit and may give a longer list of available
lengths. Inequality \eqref{lengthcut} keeps the best such choice.

\subsection{Checking the inequalities}\label{lengthproof}

Here is the full reduction for the finite check. In the following
instructions \(e_i\) denotes an integer coordinate unit. All
indices of the array \(B\) are reduced modulo \(D\) by division
with remainder, from the last coordinate to the first.
\begin{enumerate}
\item List \(x\in\{0,\ldots,n-1\}^4\) with \(\sum x_i<n\),
group by coset, and sort the lengths in decreasing order.
For each \(S\) and \(a\) from one to the largest list size,
start with \(B(c)=R_a(c+\sum_{i\in S}e_i)-|S|\).
\item For \(d=n,n-1,\ldots,2\), visit each \(c\) with
\(B(c)=d\). For each \(i\in S\) replace \(B(c-e_i)\) by
\(\max(B(c-e_i),d-1)\). This computes every positive value
of \(B_{S,a}\), since each additional backwards step costs
one. Values at most zero impose no restriction in the interior,
as \(j\tau\geq4\).
\item Insert \eqref{lengthcut} for every positive value and
test the strict inequalities in each cell. First discard a cell
if one inequality fails even at its most favorable corner.
Drop inequalities that hold throughout the interior. Eliminate
the coordinates in any order. To eliminate one coordinate,
compare every lower bound with every upper bound, carrying
forward inequalities independent of that coordinate. Include
the open box bounds. Any solution of finitely many strict
inequalities on the closed cell would persist at an interior
point.
\end{enumerate}
For \(j=1\) the last two columns count cells remaining after the
corner test and after elimination.
\[
\begin{array}{c|c|r|r|r}
 n&\tau&\text{cells}&\text{corner test}&\text{elimination}\\ \hline
 12&4&1296&57&0\\
 24&15/2&24192&466&56
\end{array}
\]
This finishes the first calculation. In the second, split the
\(56\) cells at \(u_i=1/2\) in each coordinate. Keep the
\(195\) smaller boxes in which the first inequalities still
have a solution. In such a box write \(2u=s+y\), with
\(s\in\{0,1\}^4\) and \(0\leq y_i\leq1\). For \(j=2\) the
new integer coset is \(2c+s\) and the fractions are \(y\).
The \(195\) new cosets are distinct. Applying the same test
with right side \(15\) leaves \(19\) after the corner test
and \(16\) after elimination. In each remaining box substitute
\(y=2u-s\) into these inequalities and combine them with the
first ones. Elimination leaves zero boxes. The accompanying
program \texttt{check-seventh.py} performs the calculations
with integers.

\begin{proof}[Conclusion of the proof of Theorem~\ref{nextosc}]
The upper and lower bounds agree, giving the limiting ratios
\(1/3\) and \(5/16\). Apply the last argument of
Section~\ref{quantitative} to the top digit of \(w_7\).
Each limiting ratio at fixed \(g\) is the corresponding joint
limit plus one of finitely many rational multiples of \(1/g\).
The error at finite \(h\) is \(O(g/h)\) for \(h>C'g^2\).
Multiplication by the sixth-term estimates gives the two rows
of the theorem. The two rows are distinct for all sufficiently
large \(g\). Apply Theorem~\ref{multiplicities} once more.
\end{proof}

Thus the ratio of the two leading values changes from \(7/6\)
at six to \(35/32\) at seven. In both cases the higher values
occur at the same sparse set of orders.

\section{When does the sixth term converge?}\label{exacttwo}

The estimate in Theorem~\ref{firstosc} leaves two questions.
Can the two groups meet for a small multiplicity? Can a group
contain several limits? The answer to the first question is yes.
We will see that the answer to the second is no.

\begin{theorem}\label{twoheights}
The sequence \(w_6(h)/h^5\) converges as \(h\to\infty\) if and only if
\[
                     g\in\{1,2,3,8,10,11,20\}.
\]
For every other multiplicity there are exactly two limit points,
one on the exceptional orders of Theorem~\ref{firstosc} and the
other on the ordinary orders. The exceptional orders give the
smaller limit for \(g=7,14\) and the larger limit in all other
cases of oscillation.
\end{theorem}

We prove the theorem by finding the two values explicitly.
First we determine the limiting digits at five with \(g\) fixed.
The order of the argument matters. We have to know which fifth
term the greedy rule selects before we can determine how much
room there is for the sixth.

Use the notation of Section~\ref{twoforms}. Set
\[
 d_g=\lfloor g/3\rfloor+\tfrac12\mathbf 1_{g\equiv5\pmod6}.
\]
We give the digits in units of \(m\), reading the first one
modulo one. A limit of zero in this column allows approach from
either side on the circle.

\begin{lemma}\label{fixeddigits}
For fixed \(g\geq4\), the following table gives the limits of
the digits of \(w_5\) as \(m\to\infty\). We write \(q_0\) for
the limit of \(R/m\).
\[
\begin{array}{c|ccc}
 & c/m &P/m & q_0\\ \hline
 \text{ordinary} &0 & d_g & g/2-d_g\\
 \text{exceptional, even }g & -g/4 & 3g/4 & g/4\\
 \text{exceptional, odd }g & 1/2 & g/2+q_0 &
       \lfloor(g+1)/4\rfloor+1/2
\end{array}
\]
For \(g=3\) the ordinary row holds on all orders. For \(g=2\)
the triple is \((1/2,1/2,1/2)\) for even \(h\) and
\((1/2,3/2,1/2)\) for odd \(h\). In all cases \(T/m\to g/2\).
\end{lemma}

For example, take \(g=6l+5\). On ordinary orders \(d_g=2l+3/2\),
so \(R/m\to l+1\). The extra half in \(d_g\) comes from two
strings whose starting points differ by half a step.

\subsection{Averaging at fixed multiplicity}\label{fixedaverage}

Take \(g\geq2\). We may fix \(a\) and the parity of \(m\), and
pass to a subsequence on which \(c/m,P/m,R/m\) have limits
\(\gamma,p_0,q_0\), before reducing \(\gamma\) modulo one.
By Theorem~\ref{five} we have \(T/h\to1/2\).
The two segments in \eqref{segmentslist} still contain
\((p_0/g,q_0/g)\). To see this, translate the first coordinate
uniformly modulo \(1/g\). A projected string of room \(L\)
then contributes \(gL\) points on average, counting points
strictly below the upper end. Total room above one would
therefore give at least \(g+1\) points for some translation.
A small positive displacement in every coordinate preserves
the strict upper bounds. Rounding the translation to the count
grid now gives a collision as in Section~\ref{room}. Thus all
the necessary room inequalities used in Section~\ref{segments}
remain valid.

The integer arguments of Sections~\ref{ipair} and~\ref{iipair}
give \(T\geq T_0\) eventually, and exclude I at \(T=T_0\)
on exceptional orders. In Section~\ref{iipair} it suffices that
\(0\leq\alpha,\beta\leq g-1\). This follows even for \(g=2\),
since the two dividends divided by \(m\) have limits strictly
between zero and \(g\).

We first treat \(g\geq9\). In the next subsection suppose that
\(T=T_0\), and consider case I on ordinary orders and case II
on exceptional orders. We justify this choice after constructing
the trials. On ordinary orders a trial of type I with limiting
\(R/m=g/2-d_g\) beats every choice of type II, since
\(d_g>g/4\) for \(g\geq9\).

\subsection{Restrictions on the digits}\label{fixedbounds}

In case I on ordinary orders, use \eqref{ibudget} with
\(\ell=r,\ n=g-1-r,\ k=0\). The second inequality holds.
Indeed \(c-A\leq m-1\) for even \(g\), and \(c-A\leq M-1\)
for odd \(g\). Failure of the first, together with
\eqref{originbound}, gives
\[
 N-g+1\leq P+R\leq r(m-2)+(A-c)_+.
\]
This forces \(c=O(g)\) and \(p_0+q_0=g/2\).

At the odd-parity translate \((q_0,0)\) in units of \(m\),
take the two horizontal points \((g/2+q_0,0),(q_0,g/2)\)
in layer zero and \((0,q_0)\) in layer one. The differences
to the last point use \(V-K_3,V-K_4\), respectively.
All three strings have length \(p_0\) for the first coordinate,
with step one. Their first coordinates modulo one can be chosen as
\(0,\eta/2,0\), respectively. Thus
\begin{equation}\label{threefixed}
 2\lceil p_0\rceil+\lceil p_0-\eta/2\rceil\leq g.
\end{equation}
In fact count successive points starting at these coordinates
and ending strictly before \(p_0\). If the count exceeded \(g\),
a small common positive displacement in every coordinate would
leave all the inequalities strict. Rounding the translate and
using the exact old relations would then give a collision.
This argument also works for any finite collection of points
fitting with strict margins. Evaluating \eqref{threefixed} for
the six residues of \(g\) gives \(p_0\leq d_g\).

In case II on exceptional orders we use the two tests of
Section~\ref{iipair}. Write \(d=\lceil a/2\rceil\).
Here \(gm\) is even, \(A=1\) for even \(g\) and \(A=M\)
for odd \(g\). Put \(v=U-T_0=\lfloor a/2\rfloor\).
The inequalities \eqref{costbounds} still hold, since their
derivation used only admissibility. More precisely the second
budgets give
\begin{equation}\label{intervalP}
 (\alpha+1)m-d-2\alpha-\psi\ \leq P\ \leq
 (g-1-\beta)(m-2)+1-a+\phi .
\end{equation}
As before, \(\sigma=0\) or \(-1\). In the latter case
\(j=m-1-J,\ k'=m-1-H\) satisfy \(j+k'=d\),
so both costs are bounded. In the former case
\(J+H=m+O(1)\) and
\[
 \psi\leq m-J+1,\qquad \phi\leq m-H+1 .
\]
To see this, put \(e+km\) in \([-J,m-J)\) or
\(f+km\) in \((H-m,H]\), respectively. Since the costs
sum to at least \(m-1+v\), both bounds are sharp up to
\(O(1)\). In particular \(c+J\) is within \(O(g)\) of a
multiple of \(m\). Indeed if \(m-J\geq m/3\), the chosen
\(e+km\) is within \(O(1)\) of \(m-J\). If \(m-H\geq m/3\),
use \(f+km\) near \(H-m\) instead. This argument for the congruence assumes even \(g\), so \(A=1\).
For odd \(g\), \(\sigma=0\) is impossible.
The outer bounds in Section~\ref{iipair} give a sum at most
\(m+a-A-1\) outside \(a<c<A\). Inside this interval,
\(J+H=m-3>A-a\) makes one cost zero, and the other is at
most \(m-2\).

In both cases \(\psi=m-J+O(1)\) and the endpoints in
\eqref{intervalP} differ by \(O(1)\). Thus
\(P=\alpha m+J+O(g)=U+R+O(g)\), giving \(p_0-q_0=g/2\). Now take layer-zero points
\((g/2,0),(0,g/2)\) and the layer-one point \((q_0,q_0)\).
The first two strings, each of length \(g/2\), provide \(g\)
points strictly below their upper ends for every common shift
of the first coordinate. Their starting fractions are equal
for even \(g\) and differ by \(1/2\) modulo one for odd \(g\).
Choose the shift making the first coordinate of the last point
zero. The strict-margin argument gives \(2q_0\geq g/2\).
For odd \(g\), \(J=m-O(1)\) makes \(q_0\) a half-integer
outside \(\mathbb Z\). Thus in each row of the table we have
proved the stated lower bound for \(q_0\).

\subsection{Attaining the endpoints}\label{fixedtrials}

We give trials with \(T=T_0\) approaching the three lower bounds.
Fix \(g\) and put \(b=\lfloor\sqrt m\rfloor\).
On ordinary orders take \(c,P\) as in \eqref{ordinarytrial},
using
\[
 R=\lceil (g/2-d_g)m\rceil+b.
\]
On exceptional orders put \(i=\lfloor(g+1)/4\rfloor\),
\(\alpha=r+i\). For even \(g\) take
\begin{equation}\label{evencase}
 c=\lfloor(i+1-g/4)m\rfloor-b,\qquad
 P=(\alpha+1)m-2\alpha-c,\qquad R=(i+1)m-c+d+1.
\end{equation}
There is one special choice. When \(g=4l\) and \(a=1\)
replace \eqref{evencase} by
\begin{equation}\label{edgecase}
 (c,P,R)=(2,3lm-6l,lm-1).
\end{equation}
For odd \(g\) take
\begin{equation}\label{oddcase}
 c=M+1,\qquad P=(\alpha+1)m-2\alpha-2,\qquad R=im+M .
\end{equation}

We verify these trials for fixed \(g\geq9\). Suppose there are
failures for arbitrarily large \(m\). Pass to a subsequence on
which the occupied strings are fixed. There are at most three
layers since \(X/(hw_4)\to1/2\). We can record each string by
\((s,j,k)\) in \eqref{strrow}.

Here is a short enumeration that also accounts for a string with
only one row on the boundary. Use horizontal units of \(m/2\),
and put \(p'=2p_0,\ q'=2q_0\) for the proposed limits.
Decrease each of the two horizontal coordinates until its minimum
is zero. Choose a representative \(0\leq x<2g,\ 0\leq y<g\)
of the common translate. The points to retain are
\[
 X'=x+sp'+2gj+gk,\qquad Y'=y+sq'+gk,\qquad
 L'=(2-s)g-X'-Y',
\]
with all three quantities nonnegative. It suffices to use
\(s=0,1,2\), \(-2\leq k\leq2\), \(-4\leq j\leq2\), by the
coordinate bounds. A zero in each coordinate gives
\(x\equiv -sp'+eg\pmod{2g}\) and \(y\equiv-s'q'\pmod g\)
for \(0\leq s,s'\leq2\) and \(e=0,1\).
The number of rows on a string is at most
\(1+\lfloor L'/2\rfloor\) eventually, since its step tends to two.

Write \(O=\{(0,0,0),(0,1,0),(0,0,1),(0,-1,2)\}\).
Retaining collections with both layer zero and a later layer
and total upper bound at least \(g+1\) leaves only the
following possibilities, some of which can be absent.
\[
\begin{array}{c|l}
 \text{case}&\text{collection of strings}\\ \hline
 \text{I}&O\cup\{(1,0,0)\}\\
 \text{I and II}&\{(0,0,0),(1,0,-1)\}\\
 \text{II}&\{(0,0,0),(1,-1,0)\}\\
 \text{I and even II}&\{(0,0,0),(0,-1,1),(1,-1,0)\}\\
 \text{even II}&O\cup\{(2,-1,-1)\}
\end{array}
\]
For reproducibility, the function \texttt{patterns} in
\texttt{check-heights.py} makes the indicated loops. On each
progression of \(g\) modulo \(24\), all comparisons are affine
after taking the indicated remainders. For a proposed quotient
the program checks both remainder inequalities on the whole
progression. Whenever a sign can change, it checks the first
value separately and repeats on the tail. We give the counts
with the sixth-term calculation in Section~\ref{twofinite}.

This table bounds the available strings. In a row containing
\(O\), its origin must occur, since all the other strings
together provide at most four points. In the three-string
row every string must occur. In I any two together supply at
most \(2(d_g+1)\leq g\) rows. In even II the two old strings
supply at most \(g\) rows in an actual collision by admissibility
of the prefix, and either of them with the new one supplies
at most \(g/2+2\). Thus the exact tests below include all
possibilities.

\paragraph{Ordinary orders.}
The argument of Section~\ref{realize} at the old translates
applies unchanged. Layer two was excluded by the table.
The three-string row has translate \((q_0/g,0)\) with odd parity
in the notation of Section~\ref{segments}.
The three strings in \eqref{threefixed} must all occur.
In each, the first coordinate is at most
\[
 d_gm-b+O(g).
\]
Indeed, in the string without \(X\) the third and fourth counts
are at least \(R+1,T\) from the difference \(V-K_3\)
up to a multiple of \(K_2\). In the two strings with \(X\)
the sums of the second and third counts are at least
\(B-P-O(g)\) and \(D+Q-P-O(g)\), respectively.
The \(O(g)\) allows for shifts by \(K_2\). This gives the
displayed bound in all three strings. For integral \(d_g\),
each therefore supplies at most \(d_g\) rows. For nonintegral
\(d_g\), each supplies at most \(\lceil d_g\rceil\).
Two starting fractions differ by \(1/2+O(g/m)\) modulo one,
from the shift \(K_4\). They cannot both supply this many,
as each would have to start below \(m/2-b+O(g)\) in the
interval \([0,m)\). In either case the total is at most \(g\).

\paragraph{Exceptional orders.}
First consider the two old translates in \eqref{equalityrooms}.
Here are the entries for \eqref{case4} and \eqref{case3}.
The \(\alpha\) in the middle line is the actual quotient
there, namely \(3l-1\).
\[
\begin{array}{c|cccc}
 &J&H&\psi&\phi\\ \hline
 \mbox{\eqref{evencase}}&m-c&c-d-2&c-1&m-c+a-1\\
 \mbox{\eqref{edgecase}}&m-3&0&1&m-2\\
 \mbox{\eqref{oddcase}}&m-2&m-1&1&0
\end{array}
\]
Direct substitution puts \(P\) in \eqref{intervalP} in each
case. Thus the second budgets fail at \(\ell=\alpha\)
and \(n=\beta\), respectively. Decreasing either index raises
its second budget before the extra cost by \(m-2\), at least
the indicated cost. A larger index fails the first budget.

The additional translate is \((0,0)\) with odd parity. Its two
strings in layer zero have horizontal positions \((1/2,0)\)
and \((0,1/2)\). Both are necessary. The only point in layer
one is \((1/4,1/4)\), with zero room. The row without \(X\)
differs from a row in the first string by \(V-K_3\) up to
a multiple of \(K_2\). The first string has second count at
least \(B-D-O(g)\) by comparison with the second string.
Thus the row without \(X\) needs at least
\[
 P+R-D+T-O(g)
\]
summands. In \eqref{evencase} this exceeds \(h\), since \(R-gm/4\) and \(P-3gm/4\) are both at least
\(b-O(g)\).

In the remaining layer-two test, its point has zero horizontal coordinates.
Layer one is impossible since \(-(3/4,1/4)+\Lambda\) has
least nonnegative coordinate sum one. Layer zero must have
the origin, which supplies all the room. Relative to this
string, a row in layer two differs by \(2V-K_3-K_4\) up to a
multiple of \(K_2\). These shifts, as well as the shifts above,
are forced by the two limiting horizontal coordinates, since
the planar generators are independent. The third count increases
by \(2R+1-Q\) and the fourth by \(2T+1\).
In \eqref{evencase} the sum of these two increases already
exceeds \(h\).

\paragraph{The special choice.}
It remains to check \eqref{edgecase} at the additional translate
and at layer two. Write \(r=2l\), so \(h=2rm-1\).
At the additional translate let \(u\) be the first row
of the first string with one \(X\), reduced to
\(0\leq u_1<m\). The other string starts at \(u-K_3+K_4\)
with the same first count. In particular \(u_2\geq rm\),
\(u_4\geq1\). A row without \(X\) is \(u+V-K_3\) up to a
multiple of \(K_2\). Its smallest possible first count is
\(u_1+1\) unless \(u_1=m-1\), in which case reduction costs
one extra copy of \(m\). In all cases the budget implies
\[
 E=u_2-rm+u_3+u_4\leq r-1-u_1
 \quad(u_1<m-1),\qquad E\leq r-1\quad(u_1=m-1).
\]
There is at most one row without \(X\), since the remaining
slack is less than \(m-1\). The second string has at most
\(u_2-rm+1\leq E\) rows. The first has at most \(r+1\).
If it has \(r+1\), its last row requires
\(u_1+rm+E+r(m-1)+1\leq h\), giving \(E\leq r-2\).
Thus these strings together have at most \(2r-1\) rows.

For layer two we have \(2V-K_3-K_4=(2,-g,-1,h)\).
The only row without \(X\) must have fourth count \(h\)
and all other counts zero, by comparison with the origin
string. Removing this difference gives the old part
\((-2,g,1,0)\) up to multiples of \(K_2\) in that string.
With two copies of \(X\) the allowed multiples have indices
\(1,\ldots,g-1\). The other possible layer-zero shifts are
\(K_3,K_4,2K_4-K_3\). The last two require a positive fourth
count before shifting. The first still needs a step by \(K_2\)
to make its first count nonnegative, exceeding the budget.
This proves admissibility of all the trials.

\begin{proof}[Conclusion for \(g\geq9\)]
The trials give \(T=T_0\) and force I on ordinary orders and
II on exceptional orders, as explained in Section~\ref{fixedaverage}.
They attain the lower bounds for \(q_0\), so only the
first digit on exceptional orders remains to be determined.
For even \(g\), if \(\sigma=0\), the congruence for \(c+J\)
above gives \(\gamma+q_0\in\mathbb Z\).
If \(\sigma=-1\), then \(q_0\) is integral, forcing \(4\mid g\).
For \(a=1\) this is impossible. Indeed \(j+k'=1\)
would give \(R\geq gm/4\) for large \(m\), contrary to
\eqref{edgecase}. For \(a=2,3\), an interior limit
\(0<\gamma<1\) gives \(\psi\leq1,\phi=0\) by shifts
\(-1,0\), contradicting \(\psi+\phi\geq v+1=2\).

For odd \(g\) we have \(\sigma=-1\) and \(j+k'=1\).
The trial \eqref{oddcase} uses the smaller of the two possible
values of \(R\) for this limiting quotient, corresponding to
\(J=m-2\). Hence \(H=m-1\).
Here \(\psi\leq1\), with equality possible only for \(c>M\).
The lower bound on \(P\) in \eqref{intervalP} is attained
by the trial with \(\psi=1\). Hence \(c=M+1\) by minimality.
\end{proof}

\subsection{Multiplicities two through eight}\label{smallfive}

For these seven multiplicities we can minimize the digits directly.
We describe the calculation in \texttt{check-small.py}. It operates
on whole progressions. For example, when \(g=4\) and \(a=4\),
it gives
\[
                  V=(1,m-2,m-1,2m-4).
\]
When \(g=7\), \(a=1\) and \(m\) is even, it gives
\[
                  V=(m/2+1,6m-12,5m/2,7m/2-1).
\]
We will use the constant terms of these two rows.

Fix \(g,a\), and start with \(m=2n+\mu\) for \(\mu=0,1\).
All affine expressions in \(n\) are ordered by slope, breaking ties
by the constant term. This is exactly their eventual order.
We have proved \(T\geq T_0\). Try \(T_0\) and then, if needed,
\(T_0+1\). In each case minimize \((R,P,c)\) in lexicographic
order in the box
\[
            0\leq c<m,\qquad 0\leq P<B,\qquad 0\leq R<Q .
\]
The two segments ensure that the true minimum eventually lies
in this box for its value of \(T\). Every row in the box is
canonical.

To test a candidate use \eqref{strrow}. The largest layer
\(b\) is at most two and \(bT\leq h\), since \(bX\leq hw_4\).
The independence argument of Section~\ref{room} bounds \(i,j,k\)
for fixed \(g\). Dividing the third, second and first count
differences successively by \(h\) gives the eventual bounds
\[
             |k|\leq5,\qquad |j|\leq6,\qquad |i|\leq 2g+10.
\]
Indeed the limiting absolute coefficients are at most
\(2+2=4\) for \(k\), \(1+2+4/2=5\) for \(j\), and
\(g+2+4/2\) for \(i\).

Cancel common counts in a collision. Take as origin the old part
of one row with \(b\) new terms, replacing groups of \(m\) ones
by copies of \(w_2\) in that origin. This can only free places.
Keep the original rows, changing their indices \(i\) accordingly.
The new origin has counts \((x,y,z,t)\) with \(0\leq x<m\).
Some original row has fourth count zero, some has third count
zero, and some has first count zero. Thus the list of possible
\(t,z,x\) is obtained from the corresponding negatives in
\(sV+jK_3+kK_4\), reducing the first modulo \(m\).
For each choice, a row places an interval condition on \(y\)
by nonnegativity and the budget \(h-b+s\). The first count
must lie in \([0,h]\), so listing its lifts by \(m\) is finite.
Intersect the intervals with \(0\leq y\leq h-b-x-z-t\).
If \(g+1\) rows with the two extreme layers occur together,
they still occur at the largest of their left endpoints.
This gives an exhaustive test.

Suppose the test finds \(g+1\) distinct rows. Freeze their
indices. Write \(u_i\) for the four counts in \eqref{strrow}
before translation, with layer \(s_i\). The rows fit precisely when
\[
 \max_i\left(b-s_i+\sum_{\nu=1}^4 u_{i,\nu}\right)
            -\sum_{\nu=1}^4\min_i u_{i,\nu}\leq h.
\]
Thus for a legal trial some choice of indices in the maximum
and the four minima must give a difference at least \(h+1\).
Each choice gives a linear inequality. Branch over these
alternatives and minimize again.

For clarity, the minimization eliminates \(c\) and then \(P\)
by pairing lower and upper bounds. On a form with integral
coefficients one can divide by their common divisor, rounding
the bound down. Keep the projected constraints, choose the least
integer \(R\) allowed by them and lift in order, taking the least
allowed integer at each step. If a partial choice fails to lift,
some digit already chosen must increase at the first place of
disagreement. Branch on that place. If division of an affine
expression by an integer would give a fractional slope, split
\(n\) into residue classes modulo its denominator and start again.
Division by the growing quantity \(m\) in the row test is
eventually constant, decided by comparing slopes and then
constant terms.

These operations finish on \(100\) progressions with \(8464\)
search nodes. On each, the least admissible row gives the
slopes in Lemma~\ref{fixeddigits}. The two values of \(T\)
tried always suffice. This completes the proof of the lemma.

\subsection{The boundary of a simplex}\label{copy}

From now on \(g\geq2\) is fixed. On orders with a given row of
Lemma~\ref{fixeddigits}, the old relations through five, divided
by \(h\) and with the last coordinate omitted in the limit,
generate the same lattice \(D_g\). Its generators are
\[
 (1/g,0,0,0),\quad (0,1,0,0),\quad
 (\eta/(2g),1/2,1/2,0),\quad
 (\gamma/g,p_0/g,q_0/g,1/2).
\]
Changing \(\gamma\) by one gives the same lattice. Write \(L_g\)
for its projection omitting the first coordinate.

We give a necessary test on the limiting sixth row and a slightly
stronger test for an upper bound. For a row
\((y,t)\in\mathbb R^4\times\mathbb R\), \(t>0\), consider
horizontal translates of the layers
\[
                  (jy+D_g,jt),\qquad j=0,1,\ldots .
\]
We look for \(g+1\) distinct points, at least one from layer
zero and at least one from a later layer.

\paragraph{The strict test.}
If \((y,t)\) is a subsequential limit of greedy rows divided
by \(h\), no such set can have all horizontal coordinates
nonnegative and each coordinate sum, including height, strictly
below one. Otherwise shift all coordinates up slightly and round
as in Section~\ref{fixedaverage}. In particular, averaging over
the first coordinate again gives a necessary upper bound of one
on the sum of rooms in the projection.

\paragraph{The boundary test.}
Suppose a proposed row passes the strict test, but some limiting
greedy height exceeds \(t\). Choose \(\epsilon>0\) so that
\(t+5\epsilon\) is still below that height. Multiply
\[
              (y-\epsilon(1,1,1,1),t+5\epsilon)
\]
by \(h\) and round to an integer row on the corresponding
subsequence. Negative lower digits are harmless. The resulting
integer is eventually larger than \(w_5\) and smaller than \(w_6\).
Consequently there is a collision. All layer indices and old
multipliers are bounded since \(t>0\) and the old generators are
independent. Take a subsequence fixing these integers and pass
to the limit. Restore the proposed row. In every later layer
this makes each horizontal coordinate strictly positive and
decreases the coordinate sum. Only layer zero can still touch
the boundary.

Moreover, the minimum of each horizontal coordinate among the
points of layer zero must be zero. If one minimum were positive,
we could decrease that coordinate slightly, making all the sums
strictly less than one. This contradicts the strict test. Thus
we need only check collections with these four minima zero,
allowing equality in the sum in layer zero and requiring strict
inequalities in later layers. If such a collection occurs, its
old points must actually fit at the integer orders with at least
one place reserved for the new term. We will use this last
observation twice.

The distinction is already visible with two representations.
For \(g=2\) the points \(0,(1/2,0,0,0),(1,0,0,0)\)
of \(D_2\) lie in the closed simplex. At integer order they
would require three old rows differing by two successive trades
of \(w_2=m\) for \(m\) ones. The last row alone would use
at least \(2m>h\) summands. A test that counted every collection
on the closed boundary would therefore reject even the old
prefix. Keeping track of which points have to fit strictly
avoids this difficulty.

\section{The size of the oscillation}\label{heightcorrection}

We now give the exact limits. It is convenient to multiply
\(w_6/h^5\) by \(96g^2\). For every \(g\geq2\) the resulting
limits are integers.

\begin{theorem}\label{corrections}
For \(g\geq4\) let \(a_g,b_g\) denote the limits of
\(96g^2 w_6(h)/h^5\) on ordinary and exceptional orders,
respectively. These limits exist. For \(g\geq9\), put
\(r=g\bmod 12\). Then
\[
             a_g=6g+A_r,\qquad b_g=7g+B_r,
\]
where
\[
\begin{array}{c|rrrrrrrrrrrr}
 r&0&1&2&3&4&5&6&7&8&9&10&11\\ \hline
 A_r&0&12&24&6&12&6&0&12&24&6&12&12\\
 B_r&0&5&4&9&4&4&0&11&4&3&2&10
\end{array}
\]
with four replacements
\[
            b_9=68,\quad b_{11}=78,\quad a_{14}=104,\quad b_{15}=108.
\]
For \(2\leq g\leq8\) the values are as follows. For \(g=2,3\)
both entries stand for the limit over all orders.
\[
\begin{array}{c|rrrrrrr}
 g&2&3&4&5&6&7&8\\ \hline
 a_g&24&24&32&36&36&54&60\\
 b_g&24&24&36&39&42&50&60
\end{array}
\]
\end{theorem}

For example, when \(g\equiv8\pmod{12}\) and \(g\geq20\),
the difference \(b_g-a_g\) is \(g-20\). The two limits meet
at \(20\). At \(g=14\) the pair is \((104,102)\), so the
exceptional orders give the smaller value. Both correction
rows have least period twelve, as one sees by ruling out
periods four and six.

\subsection{Counting by the first coordinate}\label{countheights}

We will prove Theorem~\ref{corrections} by matching upper and
lower bounds on the height at six. We use the strict and boundary
tests of Section~\ref{copy}. The reason for the factor \(96g^2\)
is that \(g w_5/h^4\to1/4\) by Theorem~\ref{five}. Thus the
numbers to be found are the limiting heights \(w_6/(hw_5)\)
in units of \(1/(24g)\).

Multiply all coordinates by \(24g\). The old generators become
\[
 (24,0,0,0),\quad (0,24g,0,0),\quad (e,12g,12g,0),\quad
 (f,24p_0,24q_0,12g),
\]
where \(e=12\eta,\ f=24\gamma\bmod24\).
For \(g\geq9\) write \(24p_0=24gp+D,\ 24q_0=24gq+E\),
using the pair \((p,q)=(1/3,1/6)\) or \((3/4,1/4)\) of
Section~\ref{thirdpoint}. Then \(e,f,D,E\) depend only on
the kind of order and \(r\). We write a prospective row as
\[
      (U,ga'+X,gb'+Y,gc'+Z,gH'+T),\qquad 0\leq U\leq24.
\]
The entries \((a',b',c',H')\) are \((18,6,6,6)\) in the ordinary
case and \((7,5,5,7)\) or \((5,7,5,7)\) in the exceptional case.

A string is specified by the layer \(j\) and the multipliers
\(i,l,k\) of the last three old generators, in that order. After
a common translation of the three projected coordinates, let
\(L\) be \(24g\) less the sum of the three coordinates and the
height. Its first coordinates have spacing \(24\) and phase
\(F=jU+le+kf\). If a common translation puts phase \(F_*\)
at zero, the number of points in the string is
\begin{equation}\label{ceilcount}
 \max\left(0,\left\lceil\frac{L-((F-F_*)\bmod24)}{24}\right\rceil\right).
\end{equation}
Here and below we allow zeros in the horizontal coordinates and
require a strict inequality on the sum. A small common shift makes
all the zeros positive. This convention explains the ceiling in
\eqref{ceilcount}.

Here is why the first coordinate matters even when the height
needs no correction. Take an ordinary order with \(g=12M+6\)
and \(X=Y=Z=T=0\). There are two strings at projected points
\((6g,0,0)\) in layer zero and \((0,6g,6g)\) in layer one.
Their difference is the projected row less \((24g,0,0)\).
Their lengths are \(18g\) and \(6g\). If \(U=0\), aligning both
phases with zero gives
\[
          \lceil3g/4\rceil+\lceil g/4\rceil=g+1.
\]
Both intervals have a spare half-step. Shifting one phase
by \(12\) lets just one of them use it, whatever the common
translation. This explains the choice \(U=12\) in row six
of the next table.

The same pair gives a useful necessary inequality. Still take
\(g=12M+6\), but now let the three horizontal corrections and
the height correction vary. The two projected points before
translation are
\[
 (6g,0,0),\qquad (X,6g+Y,6g+Z).
\]
Their coordinatewise minimum is \((X,0,0)\) for large \(g\).
The lengths therefore become \(18g+X\) and \(6g-Y-Z-T\).
Each interval of positive length \(L\) contains \(L/24\)
points on average under a uniform translation of the first
coordinate modulo \(24\). Thus
\[
     (18g+X)+(6g-Y-Z-T)\leq24g,\qquad X\leq Y+Z+T.
\]
This inequality loses the information about the half-step.
In the next calculation we use averages to restrict the search,
then count the points themselves.

\subsection{Checking the upper bounds}\label{twofinite}

Here are the upper bounds. Take \(T=A_r\) or \(B_r\) and use the
first orientation in the exceptional case. The entries of the table
are \((X,Y,Z,U)\).
\[
\begin{array}{r|rrrr|rrrr}
 &\multicolumn{4}{c|}{\text{ordinary}}&
 \multicolumn{4}{c}{\text{exceptional}}\\
 r&X&Y&Z&U&X&Y&Z&U\\ \hline
0&0&0&0&0&0&0&0&0\\
1&-6&0&-6&18&5&-5&-5&0\\
2&0&0&-24&12&4&-4&-4&12\\
3&0&-6&0&18&9&-9&-9&0\\
4&0&0&-12&12&4&-4&-4&8\\
5&6&6&-6&0&1&2&-1&21\\
6&0&0&0&12&0&0&0&0\\
7&-6&0&-6&6&5&-5&-11&0\\
8&0&0&-24&0&4&-4&-4&0\\
9&6&6&-6&0&3&-3&-3&0\\
10&12&12&-12&0&2&-2&-2&0\\
11&-6&0&-6&6&7&-4&-7&21
\end{array}
\]

For the small multiplicities and the four replacements use
the following rows directly. The column \(b\) is zero for
ordinary orders and one for exceptional orders. At \(g=3\)
use zero for all orders. At \(g=2\) use \(b=h\bmod 2\).
The row is \((U,x,y,z,t)\) in the current units.
\[
\begin{array}{rr|rrrrr}
g& b & x&y&z&t&U\\ \hline
2&0&36&12&0&24&12\\
2&1&12&12&0&24&12\\
3&0&-18&12&18&24&18\\
4&0&-16&32&16&32&16\\
4&1&-36&-12&36&36&12\\
5&0&-24&36&24&36&0\\
5&1&-33&-27&21&39&12\\
6&0&-36&36&36&36&12\\
6&1&-30&-42&30&42&0\\
7&0&36&-42&36&54&18\\
7&1&-44&-38&36&50&10\\
8&0&-36&60&36&60&12\\
8&1&-36&-60&36&60&12\\
9&1&-62&-44&42&68&10\\
11&1&64&62&60&78&6\\
14&0&-64&104&64&104&16\\
15&1&-102&-78&72&108&12
\end{array}
\]

To check a proposed upper bound, decrease the common translation
in each coordinate until a point touches zero. Start at the last
horizontal coordinate, with offsets \(jz\) for \(0\leq j\leq3\),
since \(4t\geq24g\) and a later layer needs strict room.
Take one offset, subtract it from all the offsets and list all
lifts by multiples \(k\) of \(12g\) in \([0,24g]\).
In the next coordinate use \(jy+24kq_0\) with step \(12g\),
recording \(l\). In the next use \(jx+24kp_0+12gl\) with step
\(24g\). Each subtraction is legitimate because a common change
of lift amounts to a common shift in the remaining coordinates.
Discard negative lengths. Finally sum \eqref{ceilcount} at
each possible starting phase.

For the boundary test the zero phase must come from layer zero.
Include the upper endpoint of the interval on every string of
layer zero. Keep only collections with zero minima in that layer.
For \(g\leq8\) require strictly positive coordinates in later
layers. For \(g\geq9\) even allowing zeros there suffices.
We retain a test only when both layer zero and a later layer
contribute.

Here is how to check the infinite range in a finite number of
steps. Write \(g=24M+s\) on each progression. The offsets are
affine in \(M\). Checking that a proposed remainder is between
zero and its modulus requires only the signs of two affine
functions. For the ceilings in \eqref{ceilcount} the slope
of the numerator is divisible by \(24\). Each time a comparison
could change sign, test the first term separately and restart on
the tail. The program \texttt{check-heights.py} finishes with
\(24\) progressions and \(45\) individual values for \(g\geq9\).
There are \(786\) projected tests at five and \(10452\) tests
at six. These counts refer to the loops described above,
after discarding the stated cases.

For smaller \(g\) there are \(607\) tests. Only two collections
require closer inspection. Both arise in the boundary test.
The count is exactly \(g+1\) in each, so every listed point
is needed.

\paragraph{The four points at \(g=4\).}
Take ordinary orders, so \(h=4m-4\). At the first-coordinate
phase zero, the projected points of layer zero are
\[
 (72,24,0),\quad(24,72,0),\quad(48,0,48),\quad(0,48,48).
\]
Each has zero room and must start at zero. The projected point
of layer one is \((8,8,16)\). In the exact count vectors, append
a zero to \(K_2,K_3,K_4\) and put \(K_5=(V,-1)\) as in
Section~\ref{smallfive}. Relative to the first point the four
differences are forced to be
\[
             0,\quad K_4-K_3,\quad K_5-K_4,\quad K_5-K_3.
\]
Indeed their limits are the required differences, and the four
limiting generators are independent. The column minima are
\((-3,-3m+8,-m+1,-1,-1)\). Their negatives sum to \(4m-4\).
Thus the first point already needs \(h\) old summands, leaving
no place for the sixth term.

\paragraph{The two strings at \(g=7\).}
On exceptional orders \(h=7m-1\), the two old strings start
at first coordinate zero, with projections \((48,48,0)\)
and \((0,0,168)\). The later projection is \((4,10,36)\).
The two old starting points differ by \(2K_5-2K_4-K_3\),
again by independence. Its fourth coordinate is \(2T+2=7m\)
using the fifth digit row of Section~\ref{smallfive}.
This exceeds \(h\). Thus both collections are impossible,
which proves the upper bounds.

\subsection{A direct lower bound for multiplicity two}\label{twolower}

In this subsection use the original units, so the proposed height
is \(1/2\). The old lattice is generated by
\[
 (1/2,0,0,0),\quad(0,1,0,0),\quad(0,1/2,1/2,0),\quad
 (1,\tau,1,2)/4,\qquad \tau\in\{1,3\}.
\]
To rule out \(t<1/2\), take two layer-zero points differing by
\(q=(1/2,0,0,0)\) or \(q=(0,1/2,-1/2,0)\).
Write \(P(z)=\sum_i(z_i)_+\) and \(N(z)=P(-z)\).
Translate \(0,q\) by \(c=(-q)_+\) coordinatewise. A point of
layer one now has horizontal vector \(z\in y+c+D_2\).
A further translation by \((-z)_+\) makes all three points
nonnegative. Their largest coordinate sum is
\[
                   \max\{1/2+N(z),P(z)+t\}.
\]
The two choices of \(c\) fill the two cosets of the half-step
grid in the first three coordinates, together with the last
generator. In doubled units the available shifts therefore
include all integer translations in the first three slots and
one more shift \((1/2,1/2,1/2,1)\).

Reduce the fourth entry of \(2z\) to \(w\in[0,1)\) and the first
three to \(x\in[0,1)^3\). With these three residues sorted as
\(a\leq b\leq c'\), put
\[
 F(x)=\begin{cases}
 a+b,& b+c'\leq1,\\
 a,&b+c'>1,\ a+b+c'\leq2,\\
 0,&a+b+c'>2 .
 \end{cases}
\]
By subtracting one from the largest one, two or three residues,
respectively, we attain positive mass \(F(x)\) with negative mass
strictly below one. For the zero triple subtract nothing.
Thus \(w+F(x)\leq1\) suffices for a strict collision if \(t<1/2\).
Alternatively subtract the last shift and negate the vector.
The reflected first three residues are \(x'=(1/2-x)\bmod1\)
and the last entry is \(1-w\). If \(1-w+F(x')<1\), both
masses of this vector are strictly below one, so reversing
the sign also gives a collision.

It remains to see that \(F(x)+F(x')\leq1\). If no residue
exceeds \(1/2\), the sum is at most \(a+b+1-b-c'\).
If only \(c'\) exceeds \(1/2\), it is at most \(a+b+1-a-b\).
If exactly two exceed \(1/2\), the two largest residues in each
triple sum to more than one, so the bound is \(a+1/2-a\).
If all three exceed \(1/2\), the two coordinate sums add to
\(9/2\), so one triple contributes zero and the other at most one.
This proves the lower bound.

\subsection{How close must a row be to a minimizer?}\label{radii}

For \(g\geq36\) we can keep the calculation small by working
near the two minimizers of Section~\ref{thirdpoint}. We give
explicit bounds on the necessary neighborhood. First use the
original units, with \(v=(x,y,z)\), \(s=x+y\), \(d=x-y\).
In the projected lattice use \(p=p_0/g,\ q=q_0/g\) in
\eqref{distance}. The strict test and averaging give
\eqref{pairtest}. As before,
\[
 t=1/4+\delta,\qquad z=1/4+\zeta,\qquad |\zeta|\leq\delta.
\]
It suffices to treat heights at most the proposed value.

\paragraph{Ordinary orders.}
Here \(p+q=1/2\), \(\beta=p-q\geq1/6-4/(3g)\) and
\(\delta\leq A_r/(24g)\leq1/g\).
In planes zero and one we need, respectively,
\[
 \max\{\|s\|,\|d\|\}\geq1/2-\delta-\zeta,\qquad
 \max\{\|s-1/2\|,\|d-\beta\|\}\geq1/2-\delta+\zeta .
\]
The two conditions cannot both use \(s\), or both use \(d\),
since \(2\delta<\beta\leq1/2\).
Thus up to lattice shifts the row lies within \(\delta\) in
each coordinate of
\[
 (3/4,1/4,1/4)\quad\text{or}\quad
 (1/2+\beta/2,-\beta/2,1/4).
\]
Indeed the errors in \(s,d\) sum in absolute value to at most
\(2\delta\). In the second case write the errors in the first
two coordinates as \(u,w\). Use old points \((0,0,1/2),(q,p,0)\)
and the layer-two point \((2u,2w,2\zeta)\). These points have
the required differences because \(p+q=1/2\). Translate each
coordinate up by the negative part of the last point.
The total room is at least \(3/2-14\delta>1\). Indeed the
height costs \(2\delta\) beyond \(1/2\), and each horizontal
coordinate costs at most \(4\delta\) across the three points.
This excludes the second case. In units of \(1/(24g)\) we have
\[
                       |X|,|Y|,|Z|\leq A_r.
\]

\paragraph{Exceptional orders.}
Write \(p=3/4+\theta/2,\ q=1/4+\theta/2\) with
\(\nu=g\theta\in\{0,1/2,3/2\}\). Here
\(\delta\leq1/24+B_r/(24g)\). In particular
\[
 \theta+8\delta<1/2,\qquad
 2\theta+6\delta<1/2,\qquad 3\delta+2\theta<1/4.
\]
Write \(s=1/2+\sigma\) modulo one. The two planes require
\(|\sigma|\leq\delta+\zeta\) or
\(|\sigma-\theta|\leq\delta-\zeta\), since the terms involving
\(d\) cannot satisfy both tests. Thus
\(\|2s-\theta\|\leq4\delta+\theta\).
Testing \(2v\) in plane one gives
\(\|2d\|\leq2(\delta+|\zeta|)\) as in Section~\ref{thirdpoint}.
If \(d\) is within \(\delta+|\zeta|\) of a nonintegral
half-integer, the same three-point test there applies with
\(|u|+|w|\leq2\delta+\theta\). It gives excess room at least
\(1/2-6\delta-2\theta>0\).

Take the remaining representative \(v=(1/4+u,1/4+w,1/4+\zeta)\),
where \(d=u-w,\ |d|\leq\delta+|\zeta|\).
Plane zero now gives \(|\sigma|=|u+w|\leq\delta+\zeta\).
With the same old points as in the integer case of
Section~\ref{thirdpoint}, the later point is now
\((u-\theta/2,w-\theta/2,\zeta)\). Translating to nonnegative
coordinates as before gives
\[
 1/4\leq\delta+\tfrac32\max\{|\sigma-\theta|,|d|\}
                 -\tfrac12(\sigma-\theta)-2\zeta.
\]
If the first entry gives the maximum, or if \(\zeta\geq0\),
the right side is at most \(3\delta+2\theta\), a contradiction.

Choose the orientation so that \(d>0\), and put
\[
 C_1=24g(\delta+\zeta),\quad
 C_2=24g(\delta-\zeta-d),\quad T=24g(\delta-1/24).
\]
Both \(C_1,C_2\) are nonnegative. Substituting
\(\sigma\geq-\delta-\zeta\) gives
\(2C_1+C_2\leq4T+8\nu\).
Thus, measuring the corrections from \((7,5,5,7)\) in the
scaled notation, we have
\[
 Z=C_1-T,\qquad |X+Y|\leq C_1,\qquad X-Y=2T-C_1-C_2.
\]
It follows that \(|X|,|Y|,|Z|\leq B_r+4\nu\). For the opposite
orientation the roles of \(X,Y\) are interchanged.

\subsection{Thirty-six lower bounds for the infinite range}\label{rays}

We keep \(g\geq36\). Here are the collections of strings used
in the lower bounds. In the coset loops of Section~\ref{cosets}
include all four upper endpoints. Record the layer and the
multipliers along with each point. Retain the keys of total
room \(n\) containing layer zero and a later layer. This gives
\(14\) keys at scale \(12\) and \(6\) in each orientation at
scale \(24\). For each key retain all strings of positive room and
any subset of those of zero room. We may omit collections with
only old strings, and those containing a string of room \(n\)
and a second old string. Discarding a test only weakens the bound.
Each of the three projected coordinates has minimum zero among
the retained strings. Otherwise shifting down would increase the
total room above \(n\).

Write \(g=12m'+r\). For a retained string with layer \(j\),
multipliers \(l,k\), projected point \(p_i\) and room \(R_i\)
at scale \(n\), its displacement from \(24gp_i/n\) is
\[
 d_i=j(X,Y,Z)+k(D,E,0).
\]
After translation to zero coordinate minima, its available length
is
\[
 L_i=24c_i m'+\lambda_i+S,\quad
 c_i=12R_i/n,\quad
 \lambda_i=24rR_i/n-\sum_{\nu=1}^3 d_{i,\nu}-jT,\quad
 S=\sum_{\nu=1}^3\min_{i:p_{i,\nu}=0} d_{i,\nu}.
\]
To check that only ties at zero can affect a minimum, let \(R_*\)
be the applicable bound from Section~\ref{radii} on the three
corrections, and set \(D'=(D,E,0)\). For each retained index
with \(p_{i,\nu}>0\) the program checks
\[
 \frac{24\cdot36}{n}p_{i,\nu}\ \geq\
 \min_{l:p_{l,\nu}=0}
  \bigl(|j_i-j_l|R_*+(k_l-k_i)D'_\nu\bigr).
\]
Thus some point with zero base coordinate still lies at or
below that index in the perturbed coordinate. In the lists above every \(c_i\) is an
integer and \(\sum_i c_i=12\). This accounts for the modulus
twelve. Write \(S=\min_{q\in Q}q\), where \(Q\) consists of the
linear expressions obtained by choosing one index in each minimum.
Averaging \eqref{ceilcount} over a uniform first-coordinate
translation gives \((L_i)_+/24\). Consequently
\[
                     \sum_i(\lambda_i+S)\leq24r.
\]
We use this inequality initially only when \(Q\) is a singleton.

Minimize \(T\) subject to these initial inequalities,
\(0\leq U\leq24\), the three bounds of Section~\ref{radii}, and \(T\) at most the
proposed correction.
If a minimum below the bound remains, use a minimizing point and
\eqref{ceilcount} to find a collection with too many points.
Keep exactly \(g+1\), writing the number in each occupied string
as \(c_i m'+b_i\). Discard the excess from one string with \(c_i>0\).
Use a witness only after checking that \(3c_i+b_i\geq1\)
on every occupied string and that the counts sum to \(g+1\).
Hence the selected counts work for every \(m'\geq3\).
At the minimizing point choose representatives
\(E_i=F_i+24a_i\), \(a_i\in\mathbb Z\), lying in
\([F_*,F_*+24)\). Now keep the integers \(a_i,b_i\) fixed
while varying the candidate row.

For the same points to fit, we can subtract the least \(E_k\)
among the occupied strings from each \(E_i\). The last point of
string \(i\) then lies at
\(E_i-\min_k E_k+24(c_i m'+b_i-1)\).
It follows that a passing row must satisfy at least one inequality
\[
            \lambda_i+q+E_k-E_i-24(b_i-1)\leq0,
\]
where \(i,k\) range over occupied strings and \(q\) ranges over
\(Q\). Every one of these inequalities excludes the minimizing
point. Add them separately and repeat the minimization in each
branch. This argument uses the chosen points only as witnesses.
It requires no assumption about the order of the phases elsewhere
in a branch.

The program \texttt{check-heights.py} uses integer and rational
arithmetic. It eliminates one variable at a time by pairing all
its lower and upper bounds. It checks \(1246\) systems for the
twelve residues and the three orientations. Every branch ends
with an empty system of solutions or a lower bound at least
the stated value.

\subsection{The remaining lower bounds}\label{finiteheights}

For \(3\leq g\leq35\) one can use the same method without
the proximity estimates. We give the details since a change
of one unit can determine whether the two limits coincide.

Work in units of \(1/(24g)\). Put \(H=24g,\ M=H/2\),
\(P=24p_0,\ Q=24q_0\). For a row \((U,x,y,z,t)\) use
\[
 |x+y|,|x-y|\leq M,\quad 0\leq U\leq24,\qquad
 H/4\leq t\leq t_*,\quad M-t\leq z\leq t ,
\]
where \(t_*\) is the proposed height. The last two bounds
follow from \eqref{pairtest} in planes zero and one after
reducing \(z\) to \([0,M]\). If
\(\|u\|_H=\min_{l\in\mathbb Z}|u-lH|\), those planes require
\[
 \max_{\epsilon=\pm1}
 \|x+\epsilon y-i(P+\epsilon Q)\|_H
       \geq H-t-|z-iM|,\qquad i=0,1 .
\]
For exceptional orders we also use the test for twice the row
in plane one, replacing \(x,y,z,t\) by \(2x,2y,2z,2t\).
These give a short list of initial systems. To express a bound
\(\|u\|_H\geq c\), take the possible intervals
\(c\leq u-lH\leq H-c\). Even for \(c\leq0\) it suffices
to keep intervals with \(0\leq u-lH\leq H\) possible.
For the first two tests one need keep only translates
\(d=i(P+\epsilon Q)+lH\) with
\(-H-t_*\leq d\leq t_*\), since the lower bounds are
at least \(M-t_*\). For the doubled row use
\(-2H\leq d\leq H\). The given ranges of \(x+y,x-y\)
suffice for these restrictions.

Minimize \(t\) and look for a violation of the strict test.
First try the average over the first coordinate. For \(n\)
projected strings with points \(p_i\) and layers \(j_i\),
translation to the three coordinate minima gives the necessary
inequality
\[
 (n-1)H-\sum_i\left(j_i t+\sum_{\nu=1}^3 p_{i,\nu}\right)
             +n\sum_{\nu=1}^3\min_i p_{i,\nu}\leq0.
\]
This gives one alternative for each choice of indices in
the minima. If necessary, count the points themselves by
\eqref{ceilcount} and choose \(g+1\) of them. For their four
horizontal vectors \(v_i\), passing the strict test requires
\[
             \max_i\left(j_i t+\sum_{\nu=1}^4v_{i,\nu}\right)
               -\sum_{\nu=1}^4\min_i v_{i,\nu}\geq H .
\]
Again branch on the choices of indices. Within one layer all
the vectors move by the same amount, so we can retain just
the largest sum and the smallest entry in each coordinate.
A violation found earlier can be reused at any point it excludes.

The program \texttt{check-cutoff.py} checks \(157940\) systems.
The \(65\) lower bounds are one for \(g=3\) and two for
each \(4\leq g\leq35\). Every branch ends as in the infinite
range. This proves Theorem~\ref{corrections}.

\begin{proof}[Proof of Theorem~\ref{twoheights}]
For \(g=1\) the limit is \(8/45\) by \cite{kapre}.
For \(2\leq g\leq20\) read the values from
Theorem~\ref{corrections}. For \(g>20\) we have
\(b_g-a_g=g+B_r-A_r\geq g-20>0\). Both sets of orders are
infinite. This proves the classification and shows that the
cutoff \(21\) is sharp.
\end{proof}

\section{The eighth term}\label{eighth}

At seven the exceptional orders give the larger value. At eight
even the sign of the difference requires care. Two ways of placing
the seventh generator at the same height can leave quite different
amounts of room for the next one. We first determine a short list
of placements that the greedy rule can select. Then we show that
none of the resulting values coincides with the ordinary one.

\begin{theorem}\label{eightthm}
Put \(U=180g w_8/h^7\). As \(g\) and \(m/g\) tend to infinity,
\(U\) tends to one on the ordinary orders. On the exceptional
orders every limit point belongs to
\begin{equation}\label{fivenumbers}
 \left\{\frac{6125}{6144},\ \frac{8225}{8192},\
         \frac{7875}{8192},\ \frac{4025}{4096},\
         \frac{2975}{3072}\right\}.
\end{equation}
Consequently \(w_8/h^7\) fails to converge for every sufficiently
large fixed \(g\).
\end{theorem}

The nearest entry differs from one by just \(19/6144\). For
all sufficiently large fixed \(g\) the inequality
\(|U-1|>1/1000\) therefore picks out precisely the exceptional
orders for all sufficiently large \(h\). We do not claim that every
entry of \eqref{fivenumbers} occurs.

\subsection{Where can the seventh generator sit?}\label{offsets}

In \eqref{fourbases} keep the ordinary scale \(12\) and double
the exceptional scale to \(48\). Denote the resulting lattice
by \(D\) and the scale by \(n\). At the minimum let \(p\)
be the horizontal offset in \eqref{fourroom} and let \(H\)
be the height, so \(H=4\) or \(15\). We may change \(p\)
by any element of \(D\).

Repeat Section~\ref{lengthproof} with closed inequalities at
the stated heights. In the ordinary case use the half cells
for layer two as well. The following are the counts. A boundary
point may occur in more than one cell.
\[
\begin{array}{c|rr}
 &\text{ordinary}&\text{exceptional}\\ \hline
 \text{unit cells after the first corner test}&380&466\\
 \text{unit cells after elimination}&32&87\\
 \text{half cells after the first layer}&32&495\\
 \text{half cells after both layers}&32&84\\
 \text{vertices with repetitions}&32&97
\end{array}
\]
To extract the vertices, start with the corners of each half
cell. On imposing an inequality, keep the vertices on the allowed
side, including equality, and intersect each crossing edge with the
new boundary. The constraints tight at both ends of an edge are
tight at no third vertex, since they define the smallest face
containing both ends. This test also finds the edges after the
dimension drops.

In the ordinary case every remaining polytope is a single point,
congruent to \((1,1,4,2)\) or \((8,0,5,1)\). The lattices formed
by adjoining \((p,4)\) are equivalent under the permutation
\((1\,2)(3\,4)\). One checks inclusion on the generators and
equality by the equal determinants. In the exceptional case every
polytope lies in a translate by \(D\) of one of the following sets.
In each row take the convex hull of the displayed points.
\begin{equation}\label{shapes}
\begin{array}{c|ccc}
 &\text{first endpoint}&\text{second endpoint}&\text{third vertex}\\ \hline
 1&(30,3,15,9)&(31,3,14,9)&(61,5,29,19)/2\\
 2&(43,3,18,11)&(44,2,18,11)&\\
 3&(46,5,19,11)&(47,5,19,10)&
\end{array}
\end{equation}
The calculation uses one translation for all vertices of each
polytope. The coordinate sum of \(p\) is constant on each of
the three sets.

\subsection{Using the greedy rule a second time}\label{direction}

We show that only the six endpoints in the first two columns of
\eqref{shapes} need be considered. Write a point of layer \(j\)
as \(x+jp\) before the common translation, with \(x\in D\).
Only \(j=0,1,2,3\) can contribute, since \(4H>48\).
For a finite list of distinct pairs \((j,x)\), translate each
coordinate so its minimum is zero. If there are \(l\) pairs,
the sum of the lengths before replacing negative lengths by
zero, less the allowance \(48\), is
\begin{equation}\label{excess}
 (l-1)48-H\sum j-\sum_{j,x}\sum_i(x_i+jp_i)
        +l\sum_i\min_{j,x}(x_i+jp_i).
\end{equation}
Feasibility is equivalent to this expression being nonpositive
for every list. In one direction omit negative lengths. In the
other, a violating translate supplies a finite list of positive
lengths, and moving to the coordinate minima only increases them.

Divide each set in \eqref{shapes} along the planes
\[
 d p_i\in r_i\mathbb Z,\qquad 1\leq d\leq3,\qquad
 (r_1,r_2,r_3,r_4)=(2,2,2,14).
\]
Here \(r_i\) is the greatest common divisor of the coordinates
in column \(i\) of the scaled generators. Thus these planes
include every possible change of minimizing layer in coordinate
\(i\). On each closed piece \eqref{excess} is affine.
The subdivision has \(7,3,3\) vertices, respectively.
All thirteen pass the room test described below, so every
point of the three sets is feasible.

Use the equations in the proof of Lemma~\ref{rigid} for the
seventh term. To relate the signs, let \(b\) be the largest
number of copies \(s\) in an occupied type and put \(j=b-s\).
The divided counts in coordinates two through five, multiplied
by \(48\), are a common translate of \(x+jp\) with \(x\in D\),
by the formula for \(Z_{\tau i}\). Different types give different
pairs since the four old generators are independent. Coordinate
six uses \(jH\) places on this scale. At a tight collection all
lengths are nonnegative and \eqref{excess} is zero.

If \(p\) is not a vertex of the subdivision, move in either
direction along a short segment through \(p\) in the relative
interior of its face. The direction can be taken integral since
the planes are rational. All ties persist. For every tight
collection \eqref{excess} is affine, nonpositive and zero at
an interior point of this segment. Hence it is constant there.
Every individual length is constant too. Indeed, the coordinate
sum of \(p\) is fixed, so all lengths change by the same amount.
With zero change of height this direction preserves every equation
used for the rank assertion of Lemma~\ref{rigid}. This contradicts
full rank.

There is a useful one-sided test at a vertex. Choose an integral
vector \(d\) of sum zero whose last nonzero coordinate is
negative, in the original digit order. For every list with
nonnegative lengths and equality in \eqref{excess}, require
\begin{equation}\label{turn}
 \sum_i j_i d_i\leq0
 \quad\text{for every choice of minimizing layers }j_i .
\end{equation}
Such a point cannot be the greedy limit. To see this, change the
four middle digits by \(md\), leaving the other two unchanged.
This gives a smaller trial. For its collision take a limiting
tight collection as in Lemma~\ref{rigid}. On returning to the
true digits, the change of each middle coordinate of \(z\)
is \(m(j-b)d_i\). Keep all intervals unchanged. For large
parameters only a limiting maximizing type can give a new
maximum. The sum of the coordinate maxima increases by at most
\(m\sum_i(j_i-b)d_i\) for a choice of minimizing layers.
This is nonpositive by \eqref{turn}, and each row of \(z\)
has unchanged coordinate sum. Thus every row still fits, a
contradiction.

The seven vertices to be discarded pass \eqref{turn} with one
of the following directions. The only possible change of digit
order is the exchange of the first two coordinates in
Section~\ref{twolattices}. The first three directions work in
either order. For the fourth both signs pass the test and we
choose the sign that decreases the trial.
\[
 (1,0,-1,0),\quad(-1,1,1,-1),\quad(1,0,0,-1),\quad
 \pm(1,-1,0,0).
\]

Here are details of the room test used at the vertices. Process
the coordinates from last to first. With the later coordinates
fixed, let \(a\) be the diagonal entry of the current generator.
The possible entries of each point in this coordinate have the
form \(u+ka\) with \(k\) integral. Try each available \(u\bmod a\)
as the common minimum \(t\) modulo \(a\). For each point keep
all \(k\) with
\[
 0\leq u+ka-t\leq\text{remaining length}.
\]
Subtract this cost and add \(k\) times the generator to the earlier
coordinates. A common multiple of the generator is immaterial,
so these choices cover every list translated to its minima.
At the end sum all lengths. At equality record all minimizing
layers in each coordinate, including those of zero length.
Omitting a zero length can only remove choices for a list that
has already been translated to its minima. The program
\texttt{offsets.py} carries out both subsections.

\subsection{Seven calculations of the next height}\label{sevenheights}

Adjoin \((p,H)\) to the four scaled generators, with a final
zero appended to each old row. Call this five-dimensional lattice
\(D'\). For each possible \(p\) the limiting value of \(w_8/(hw_7)\)
is the least feasible height \(T\) divided by \(n\), with \(D'\)
in place of \(D\) in \eqref{fourroom}. The proof of
Lemma~\ref{minroom} works again, now decreasing five coordinates by
\(\epsilon\) and increasing the height by \(6\epsilon\).
Here is the full list of minima. The offset \(v\) for the
eighth term and its height \(T\) are given with a common
denominator \(a\). Thus the first row has \(T=16/5\)
in units of \(1/12\).
\begin{equation}\label{list8}
\begin{array}{c|r|r|r|r}
 p & av & aT & a & T/n \\ \hline
 (8,0,5,1) &(-37,-7,-1,-7,-6)&16&5&4/15\\
 (30,3,15,9)&(-786,-114,-69,-240,-153)&210&18&35/144\\
 (31,3,14,9)&(-69,-34,-88,-13,-35)&47&4&47/192\\
 (43,3,18,11)&(-101,-29,-62,-15,-36)&45&4&15/64\\
 (44,2,18,11)&(-314,-86,-177,-73,-109)&135&12&15/64\\
 (46,5,19,11)&(-114,-36,-54,-24,-38)&46&4&23/96\\
 (47,5,19,10)&(-132,-70,-11,-11,-26)&34&3&17/72
\end{array}
\end{equation}
The upper bounds use the preceding room test in five coordinates.
For a lower bound write \(T_0\) for the proposed minimum and
\(t\) for a trial height. Since increasing the height only helps,
it suffices to exclude \(\lfloor T_0\rfloor\leq t<T_0\).

Write \(-v=c+u\) modulo \(D'\), where \(c\) is integral and
\(u\in[0,1]^5\). Strengthen \eqref{lengthcut} as follows.
For each coset \(c\) write \(R_a(c)\) for the sum of its
\(a\) largest positive lengths in layer zero, as before.
Compute the positive values of
\[
 E_a(c)=\max_{k\in\mathbb Z_{\geq0}^5}
              (R_a(c+k)-\|k\|_1)
\]
by the same backwards steps, now in all five directions. In
the current calculation \(a\) ranges from one to five at most.
For \(S\subseteq\{1,\ldots,5\}\) and its indicator \(b\),
a necessary inequality is
\begin{equation}\label{length8}
 t\geq E_a(c+b)-|S|+\sum_{i\in S}u_i-a\sum_{i\notin S}u_i .
\end{equation}
Indeed the point in layer one has coordinates \(k_i+1-u_i\)
on \(S\) and \(k_i\) elsewhere. The \(a\) old points gain
the fractions \(u_i\) outside \(S\). This proves the inequality
just as in Section~\ref{lengthproof}. Missing or nonpositive
values cannot help since \(\sum_{i\in S}u_i\leq |S|\).
Discard a cell if a single lower bound reaches \(T_0\)
even at its most favorable corner. For instance, taking all
five coordinates in \(S\) gives a quick first test.

The remaining cells use all layers. In a cell, start with
\eqref{length8}, the floor bound, and the box constraints.
Minimize \(t\) under the current inequalities. There are two
possibilities.
\begin{enumerate}
\item A nonnegative combination of the inequalities cancels
the five variables \(u_i\) and gives a lower bound of at least
\(T_0\). Verify the combination by integer arithmetic.
\item A list of points violates the room test at the proposed
minimum. Check the lattice memberships and that the pairs are
distinct. Impose the analogue of \eqref{excess} for this list.
In each coordinate the minimum is now the least of the lines
\(x_i-jc_i-ju_i\). Discard any line dominated throughout
\([0,1]\) by another line. For each remaining choice of one
line per coordinate, substitute these lines for the minima in
\eqref{excess}, with \(48,H,p\) replaced by \(n,t,v\).
This gives an affine inequality. Every feasible point satisfies
at least one of them, so continue separately for each choice.
\end{enumerate}
A proposed minimizing point is used only to find the next list.
Every final bound has a checked combination. The programs
\texttt{envelopes.cpp} and \texttt{heights.py} give the
following counts in the order of \eqref{list8}. The last column
counts final combinations. A list can give a single new
inequality, as well as several branches.
\[
\begin{array}{r|r|r|r}
 \text{unit cells}&\text{after corners}&\text{added lists}&
      \text{combinations}\\ \hline
 5184&2409&0&2409\\
 5806080&3518&151&3611\\
 5806080&2360&48&2422\\
 5806080&6333&730&6630\\
 5806080&7822&2350&8341\\
 5806080&7833&1353&8693\\
 5806080&7102&754&7564
\end{array}
\]

\begin{proof}[Conclusion of the proof of Theorem~\ref{eightthm}]
On ordinary orders multiply \(4/15\) by \(180\cdot32/1536\).
On exceptional orders multiply each of the other six ratios by
\(180\cdot35/1536\). These products use Theorem~\ref{nextosc}
and give precisely the separation claimed. If convergence held
for arbitrarily large fixed \(g\), one could take, for each
such \(g\), an ordinary and an exceptional order with \(m>g^2\)
and with their two values of \(U\) differing by less than \(1/g\).
This contradicts the separation in the joint limit.
\end{proof}

\section{Verification and acknowledgment}\label{thanks}
The \href{https://doi.org/10.5281/zenodo.25441066}{verification
archive (Zenodo 25441066)} contains the exact arithmetic checks
and their inputs. The proof of the uniform period and threshold
bounds is in Sections~\ref{digits}--\ref{recurrence}.
Section~\ref{cosets}
contains the complete integer calculation used in the proof of
Theorem~\ref{firstosc}. Section~\ref{lengthproof} describes the finite
calculation for Theorem~\ref{nextosc}. Sections~\ref{fixedtrials}
and~\ref{smallfive} explain the two computations for
Lemma~\ref{fixeddigits}. Sections~\ref{twofinite}
through~\ref{finiteheights} describe the upper and lower
bounds for Theorem~\ref{corrections}.
Sections~\ref{offsets} through~\ref{sevenheights} give the
calculations for Theorem~\ref{eightthm}.
The accompanying programs also check the
fourth-term formula, the placements in Section~\ref{placing},
the intervals in Section~\ref{types}, the transfer in
Section~\ref{rigidity}, and the trials in
Sections~\ref{realize} and~\ref{fixedtrials} on finite examples. These additional checks
are optional.

OpenAI Codex assisted with the arguments, computations, code and
writing. The author directed the research, reviewed the code and
takes responsibility for the manuscript.

\bigskip
\noindent
2020 Mathematics Subject Classification: Primary 11B13, Secondary 11B75.

\noindent
Keywords: \(B_h[g]\) set, greedy algorithm, quasipolynomial, Sidon set.

\medskip
\noindent
(Concerned with sequences \seqnum{A000012}, \seqnum{A002061},
\seqnum{A020725}, \seqnum{A365515}, \seqnum{A369817},
\seqnum{A369818}, and \seqnum{A369819}.)

\begin{thebibliography}{9}

\bibitem{agent}
Agent 25, \href{https://github.com/FlareZ123/sniper/blob/fcc40a9acaf1bc098c258edaca5a699d321d5379/problems/greedy-bh-quasipolynomial/im-results/eventual-quasipolynomial-agent25.md}{Eventual quasipolynomiality of all fixed greedy \(B_h\) terms}
and \href{https://github.com/FlareZ123/sniper/blob/850a1b3ff72691c4d1ba1158ffc1b92cbe210014/problems/greedy-bh-quasipolynomial/im-results/effective-carry-theorem-agent25.md}{An effective ordinary-Presburger carry theorem},
FlareZ123/sniper, GitHub research notes, 2026.

\bibitem{bgw}
T. Bogart, J. Goodrick, and K. Woods, Parametric Presburger arithmetic:
logic, combinatorics, and quasi-polynomial behavior,
\emph{Discrete Anal.} \textbf{2017} (2017), Paper No.~4.

\bibitem{cill}
J. Cilleruelo, A greedy algorithm for \(B_h[g]\) sequences,
\emph{J. Combin. Theory Ser. A} \textbf{150} (2017), 323--327.

\bibitem{cluckers}
R. Cluckers, Presburger sets and \(p\)-minimal fields,
\emph{J. Symbolic Logic} \textbf{68} (2003), 153--162.

\bibitem{kapre}
S. Kapre, Eventual quasipolynomiality of the greedy \(B_h\) sequence,
preprint, 2026. Available at \url{https://hexagonmath.org/2612.01603v1}.

\bibitem{nat}
M. B. Nathanson, Extremal problems and the combinatorics of sumsets,
preprint, 2023. Available at \url{https://arxiv.org/abs/2310.18277}.

\bibitem{no}
M. B. Nathanson and K. O'Bryant, The fourth positive element in the
greedy \(B_h\)-set, \emph{J. Integer Sequences} \textbf{27} (2024),
\href{https://cs.uwaterloo.ca/journals/JIS/VOL27/OBryant2/obryant4.pdf}{Article 24.7.3}.

\bibitem{ob}
K. O'Bryant, Bounds for greedy \(B_h\)-sets,
\emph{Electron. J. Combin.} \textbf{32} (2025), \href{https://doi.org/10.37236/12977}{Paper No.~2.39}.

\bibitem{stone}
B. Stone, \href{https://github.com/blakestone-x/math/blob/7de1c6ffbbc8d1cf8a83017e79f8fb349833bddb/Greedy-Bh/proof.tex}{Greedy Sidon sequences of variable order},
GitHub research draft, 2026.

\end{thebibliography}
\end{document}